\documentclass[12pt,a4paper]{article}
\usepackage[hmargin=26.7mm,top=23mm,bottom=25mm]{geometry}
\usepackage{amsmath,amsthm,needspace,microtype}
\usepackage[hidelinks]{hyperref}
\usepackage[T1]{fontenc}
\usepackage{newtxtext,newtxmath}

\AtBeginDocument{\fontsize{12bp}{19bp}\selectfont}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\PP}{\mathbb P}
\newcommand{\EE}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\ind}{\mathbf 1}

\newcommand{\cI}{\mathcal I}
\newcommand{\cD}{\mathcal D}

\newcommand{\cP}{\mathcal P}
\newcommand{\dd}{\,d}

\newcommand{\eps}{\varepsilon}

\newcommand{\sgn}{\operatorname{sgn}}

\newcommand{\cX}{\mathcal X}

\newcommand{\cB}{\mathcal B}

\newcommand{\cC}{\mathcal C}
\newcommand{\Z}{\mathbb Z}
\hypersetup{pdftitle={The moving-trap conjecture for two-species annihilation},pdfauthor={Zirun Nie},pdflang={en}}
\begin{document}
\begin{center}
{\fontsize{19bp}{23bp}\selectfont\bfseries The moving-trap conjecture for\\ two-species annihilation\par}
\vspace{6pt}{\large Zirun Nie\par}
{\small Qiuzhen College, Tsinghua University\par}
\vspace{3pt}Version 4.0, 27 December 2026
\end{center}

\noindent\textbf{Abstract.}
The moving-trap conjecture of Drewitz, Gärtner, Ramírez and Sun for
two-species annihilation holds in every dimension $d\ge2$ and
fails on the line for every pair of unequal positive Poisson
intensities. On the line at equal jump rates we prove that the
minority density has negative logarithm asymptotic to
$\mathcal R\sqrt t$ at every fixed bias, with the same constant
for all positive reaction rates, including instantaneous annihilation.
The constant is a minimum of the initial and transport costs of a
charge evolution. A symmetric minimizer exists. We prove a path
large deviation principle, turn one survivor into a positive density
and use polarization of signed transport to handle rapid crossings
at finite reaction rates. At a two-to-one intensity ratio the cost
at equal jump rates is less than $0.358141$ times the trap
prediction. For unequal
jump rates the exact fixed-bias formula on the line holds for
instantaneous reaction. We also find the exact coefficient of
$\delta^2\sqrt t$ on the line as time tends to infinity and then
the initial excess $\delta$ tends to zero. At common jump rate $a$
and limiting initial charge variance $\sigma^2$ the coefficient
is $\sqrt{\pi a}/\sigma^2$.

\section{Minority decay and the excess density}\label{sec:rates}

Drewitz, Gärtner, Ramírez and Sun~\cite[Section 1.3.3]{DGRS}
asked whether the logarithmic decay constant in the unequal-density
reaction $A+B\to\varnothing$ can be read off from a single walker
surviving among Poisson traps. They proposed using the
initial excess of the majority over the minority as the trap intensity. Their conjecture
concerns independent Poisson initial counts, equal jump rates and
instantaneous reaction. In that setting Bramson and
Lebowitz~\cite{BL} had determined the orders $\sqrt t$, $t/\log t$
and $t$ for the negative logarithm of the minority density in
dimensions one, two and three or higher, respectively.

Even after waiting for the minority to become sparse, a collision
can remove a majority walker about to reach the tagged particle.
On the line a second mechanism changes the answer. Changing the
initial imbalance on a diffusive interval and avoiding the traps
both cost order $\sqrt t$ on the logarithmic scale.

\subsection{The particle systems}

On $\Z^d$ particles of types $A$ and $B$ make independent continuous-time
simple symmetric walks at total jump rates $a,b>0$. Each co-located
opposite pair annihilates at rate $\kappa\in(0,\infty)$, independently
of other pairs. We include $\kappa=\infty$, immediate pairwise
cancellation on contact, including at time zero. Let $A_t(x),B_t(x)$
be the live counts and $\rho(t)=\EE A_t(0)$. We take either of the
following independent initial laws across sites.
\begin{itemize}
\item In the Poisson law the two counts before any cancellation are
independent Poisson variables of means $0<\alpha<\beta$.
\item In the sign law each site carries a single $A$ with probability
$\alpha=p\in(0,1/2)$ and a single $B$ otherwise, with $\beta=1-p$.
\end{itemize}
Write $\delta=\beta-\alpha$. For $v>0$ let $S_v(t)$ be the annealed
survival probability up to $t$ of one rate-$a$ walker among independent
rate-$b$ walkers started from a Poisson field of intensity $v$, with
the same pair reaction rate $\kappa$. Here annealing includes the
initial field, all walks and the reaction clocks.
By~\cite[Theorem 1.1]{DGRS},
\begin{equation}\label{eq:trap}
 -\log S_v(t)\sim
 \begin{cases}
 v\sqrt{8bt/\pi},&d=1,\\
 \pi b v\,t/\log t,&d=2,\\
 \lambda_d(a,b,\kappa,v)t,&d\ge3,
 \end{cases}
\end{equation}
where $\lambda_d$ is the positive finite annealed Lyapunov exponent.

\begin{theorem}\label{th:rates}
For either initial law and all the indicated rates, if $d\ge2$ then
\[
 \lim_{t\to\infty}\frac{\log\rho(t)}{\log S_\delta(t)}=1 .
\]
In dimension one, for the Poisson law and every $0<\alpha<\beta$,
\begin{equation}\label{eq:strict}
 \limsup_{t\to\infty}\frac{\log\rho(t)}{\log S_\delta(t)}
 \le 1-(2-\sqrt2)\frac{\min\{\alpha,2\sqrt\alpha(\sqrt\beta-\sqrt\alpha)\}}{\delta}<1.
\end{equation}
In particular, when $\beta=2\alpha$ this ratio has limit superior at
most $9-6\sqrt2<0.515$ by this formula. Direct evaluation of the
integral in \eqref{eq:cost} sharpens this to a strict bound of $0.3770618$. For either law on the line, $-\log\rho(t)\asymp\sqrt t$ at fixed
positive bias. As $\delta\downarrow0$,
\begin{equation}\label{eq:order}
 c\delta^2\le
 \liminf_{t\to\infty}\frac{-\log\rho(t)}{\sqrt t}
 \le\limsup_{t\to\infty}\frac{-\log\rho(t)}{\sqrt t}
 \le C\delta^2,
\end{equation}
where $c,C>0$ may be chosen uniformly for Poisson intensities in any
fixed compact subinterval of $(0,\infty)$ and for the sign law near
$p=1/2$. In each time limit the initial law and the rates are fixed.
\end{theorem}

Theorem~\ref{th:small} identifies the exact coefficient in
\eqref{eq:order}. If the initial charge variance tends to
$\sigma^2\in(0,\infty)$ then, after division by $\delta^2$, both
middle quantities tend to $I(a,b)/\sigma^2$, with $I$ given by
\eqref{eq:action} and $I(a,a)=\sqrt{\pi a}$. For instantaneous reaction we also
obtain the limit at every fixed bias,
\begin{equation}\label{eq:fixedearly}
 -\log\rho(t)\sim\mathcal R\sqrt t\qquad(d=1,\ \kappa=\infty).
\end{equation}
For the Poisson law with $a=b$, Theorem~\ref{th:finite}
extends \eqref{eq:fixedearly} with the same constant to every
$\kappa>0$. In this case Corollary~\ref{cor:stationary} gives a
symmetric minimizing evolution with vanishing trace of the
majority on the stationary line $x=0$. At a two-to-one Poisson
intensity ratio with equal speeds, Corollary~\ref{cor:trial}
improves the bound $0.3770618$ to $0.358141$. The constant in
Theorem~\ref{th:fixed} is the infimum of the cost of a
signed density $u$ with some positive charge at time one. With
$\Psi(u)=au_+-bu_-$ and $\ell$ the initial charge rate function,
the cost is
\[
 \int_{\R}\ell(u(0,x))\dd x+
 \int_0^1\!\int_{\R}\frac{J^2}{2|\Psi(u)|}\dd x\dd s,\qquad
 \partial_s u=\tfrac12\partial_{xx}\Psi(u)-\partial_x J .
\]
Section~\ref{sec:ldp} specifies the admissible currents and common
loss measure and proves the upper bound in a path large deviation
principle. The lower bound in Section~\ref{sec:control} applies
even when the drift diverges at a phase boundary.

\subsection{Unequal speeds and the comparison method}

Johnson, Junge, Lyu and Sivakoff~\cite[Section 1]{JJLS} record the
predicted extension of the logarithmic orders to unequal jump rates
in their equation~(2) and the discussion following~(3).
Theorem~\ref{th:rates} gives these orders for two positive speeds.
In $d\ge3$ the coefficient has order $\delta$ near balance by the
stationary-target lower bound in~\cite[Theorem 1.1]{DGRS} and Jensen's
inequality applied to the number of possible contacts. Indeed the
mean number of distinct free traps hitting a moving target is at most
$\delta(1+(a+b)t)$ by counting contacts at time zero and at jumps.
Our assumption $b>0$ excludes stationary holes, for which different
decay laws arise.

The analysis of unequal diffusivities by Qiu~\cite{Qiu} treats the
balanced limit, the crossover near balance and occupation times.
In particular the proof of Theorem~5 there gives bounds of every
polynomial order for the minority tail with biased signs. We give
the short preliminary argument for our two initial laws in
Section~\ref{sec:fields}. Here the main issue is the exponential
scale and its leading constant at a fixed bias.

To explain the comparison, prescribe finitely many times and positions
of a target. Let $f(s,x)$ be the probability that a free majority
walker starting there will hit one of the remaining observations.
If a minority walker kills a majority walker at $(s,x)$, the loss
of a potential hit has conditional probability $f(s,x)$. At equal
speeds $f$ decreases in conditional expectation along a minority path.
At different speeds we bound how much the minority walker can gain
by choosing when to stop. Proposition~\ref{prop:stop} gives a loss
strictly smaller than a logarithm, uniformly in the number of target
observations. In the plane a full logarithm would use up the entire
gain from the small probability of hitting the target after a time gap.
Sections~\ref{sec:restart} and~\ref{sec:upper} convert the stopping
estimate into an exponential comparison. Section~\ref{sec:lower} proves
the reverse bound. Sections~\ref{sec:line} and~\ref{sec:tilt} treat the
distinct effects of crossings and initial imbalances on the line.

Sections~\ref{sec:small}--\ref{sec:exact} determine the small-bias
coefficient. A single surviving particle has zero mass in a
macroscopic limit. To detect one, we combine a compactness principle
for rare events with an estimate on the number of reactions forced
in a final time window.

At a fixed bias the cost of controlling the particle motions is
on the same scale as the initial cost. Two difficulties arise in
\eqref{eq:fixedearly}. A trajectory supporting just one survivor
may pass through a narrow gap with no macroscopic minority density.
In Section~\ref{sec:amplify} we find a tube for many particles by
looking at the last deaths on the limiting trajectory. Deleting
a few initial majority labels keeps the tube clear. Conversely a
drift of finite cost for a target evolution could be too expensive
under an approximation to it. We restrict the applied drift by
the target mass in small cells. The sum of the two absolute charges
and the difference of the signed charges have a common diffusivity.
This identity makes the limiting control exact.

At a finite reaction rate a single particle can cross many others
without reacting. For example, a walk making order $\sqrt t$
successive jumps in one direction over a time of order $\sqrt t$
pays a logarithmic cost of precisely the scale under study.
We allow the position of the survivor to be chosen separately
in each of many time windows. For equal speeds and Poisson counts,
Sections~\ref{sec:polar}--\ref{sec:finite} move the resulting regions
of small majority density to a common centre without increasing the
cost. The comparison acts on all the times together.

\section{Local estimates after a fixed initial bias}\label{sec:fields}

The generator of the rate-one walk is
$\Delta h(x)=(2d)^{-1}\sum_{y\sim x}(h(y)-h(x))$.
Write $P_s=e^{s\Delta}$ and $p_s(x)=P_s(0,x)$.
We use $p_s(x)\le p_s(0)\le C(1+s)^{-d/2}$ and
$p_s(x)\ge c_M s^{-d/2}$ for $s\ge1$, $|x|\le M\sqrt s$,
by Fourier inversion and the local central limit theorem.
In estimates, $c,C$ denote positive constants which may change from
line to line. Unless indicated otherwise they may depend on all fixed
model parameters. Write $\langle f,g\rangle=\sum_x f(x)g(x)$.

\subsection{One-particle discrepancies}

We recall the coupling by labelled paths and discrepancies
from~\cite{CRS}, giving the details needed for both reaction rules.
In a finite system attach to each particle a free walk and a continuous
random priority, independently. For instantaneous reactions kill an
arrival at an opposite stack together with the resident of highest
priority. At time zero remove the highest priorities within each
colour up to the common number of pairs. For finite $\kappa$ use
independent Poisson clocks of rate $\kappa$ for all opposite pairs,
effective only while both are alive and together. In both constructions
the counts have the required law. We group all randomness by starting
site, storing each pair clock at the starting site of the $A$ label
and indexing it by both labels. Label slots at every site are indexed
before sampling the initial counts. The resulting inputs are
independent across sites.

Adding one $A$ keeps the set of living $A$ labels larger by inclusion
and the set of living $B$ labels smaller. A common arrival into a stack
with an extra resident either removes the same resident in both systems,
or removes the extra one in place of the usual victim. The latter then
carries the discrepancy. If just one stack is empty, the arriving
particle can itself become the discrepancy. A collision of an extra
label with a common label, by a jump or a pair clock, can transfer
the discrepancy to the opposite colour. In every case there is exactly
one differing live label and its site is the unit discrepancy of the
signed fields $\xi=A-B$. The same argument applies with colours
reversed.

The discrepancy changes position only when its carrier jumps.
Transfers under other jumps or clock rings occur at the same site.
Revealing the paths progressively, the rate of moving is at most
$a\vee b$ and the direction upon moving is uniform. Thus if $X_0=x$,
for $t\ge1$,
\begin{equation}\label{eq:disp}
 \PP\!\left(\sup_{s\le t}|X_s-x|\ge r\right)\le C e^{-cr/\sqrt t}.
\end{equation}
Use the coordinate exponential supermartingales with parameters
$\pm t^{-1/2}$. This holds conditionally on initial counts and
priorities. For bounded times the tail is also bounded by that of a
Poisson variable with parameter $(a\vee b)t$ at the number of steps
needed to travel distance $r$.

Finite systems on expanding starting boxes define the lattice process.
For a fixed observation box and time horizon, sum \eqref{eq:disp}
over successively added outside particles. The expected number of
changes to the observed histories is finite, and the expected number
from additions beyond distance $r$ tends to zero. Thus local histories
stabilize almost surely and the limit is translation invariant for homogeneous inputs.
Single-label histories also stabilize by restricting first to a large
box containing the path up to the time horizon. At any fixed time
occupations have uniformly bounded exponential moments by domination
by free counts. The same construction can be restarted at a fixed
time using fresh increments, by truncating first to labels in a large
box at restart and using \eqref{eq:disp} and the bounded means for the
rest. These arguments also apply to nonconstant initial intensities
with a common upper bound. For homogeneous inputs each species
density equals the expected number of survivors per starting site
by translation invariance, and is nonincreasing. Since each death of
a pair removes one label of each species at the same site, the mean
losses per site agree by translation invariance. Hence
\[
 \EE B_s(0)=\rho(s)+\delta.
\]

We will use two elementary forms of concentration. On $n$ starting
sites let $Z$ be a weighted sum of one species, or of the signed field,
at a fixed time, with weights bounded in absolute value by one. Then
\begin{equation}\label{eq:bounded}
 \PP(|Z-\EE Z|\ge r)\le 2\exp(-c\min(r^2/n,r)).
\end{equation}
In fact resampling a site changes the statistic by at most the
total number of old and new particles there. Expose sites successively.
Each difference of the conditional expectations is the conditional
mean of the difference under resampling. Given the previous inputs its
absolute value has a uniformly bounded exponential moment by Jensen's
inequality. Taylor expansion at zero bounds the conditional moment
generating function by $e^{C\lambda^2}$ for $|\lambda|\le c$,
giving \eqref{eq:bounded}. The constants depend only on upper bounds
on initial intensities.

In a cube $Q$ of side $R$, for $s\le K R^2$ and fixed $u>0$, this gives
\begin{equation}\label{eq:meso}
 \PP\!\left(\left|\sum_{x\in Q}(\xi_s(x)+\delta)\right|>uR^d\right)
 \le C_{m,K,u} R^{-m}\qquad(m>0).
\end{equation}
Truncate to starting sites within $R\log^2(2+R)$ of the cube.
The expectation of the absolute change is smaller than every power
of $R^{-1}$ by \eqref{eq:disp} with horizon $\max(1,KR^2)$.
Apply \eqref{eq:bounded} to the retained sites.

\subsection{A preliminary bound for the minority}

We include the following version of the encounter argument in
Qiu~\cite[Sections 2 and 5]{Qiu} so that the input to the exponential
estimates is explicit for both initial laws.

\begin{lemma}\label{lem:rough}
For fixed $\delta>0$ and every $m>0$, $\rho(s)\le C_m(1+s)^{-m}$.
\end{lemma}

\begin{proof}
Restart at time $s$. In a cube of side $R$ suppose there are $n$
particles of type $A$ and $l$ of type $B$ with $l-n\ge\delta R^d/2$.
Use their future free paths and, for each opposite pair, give its
edge weight equal to the number of pair-clock rings during coincidence
in $[R^2,2R^2]$ after restart. For instantaneous reactions use auxiliary
independent clocks of rate one. Every edge of positive weight has
at least one endpoint dead by the end of the interval. Write $Y$ for
the sum of weights and $D_i$ for the weighted degree of vertex $i$.
With $h=R^{2-d}$ and $g=1+\int_0^{2R^2}p_{(a+b)v}(0)\dd v$,
\[
 \EE Y\ge c n l h,\qquad
 \EE\sum_i D_i^2\le C n l\big(hg+(n+l)h^2\big)
\]
conditionally on the initial positions at restart. The first bound is
the lower heat kernel estimate for the relative walk. For one edge,
integrate the probability of coincidence at two ordered times, using
the return probability from the first coincidence, and include the
Poisson diagonal. This gives the $Chg$ bound. For two distinct edges
at one vertex, condition on its entire path. The other walkers and
pair clocks are independent and each conditional expected weight is
at most $Ch$ by the heat kernel upper bound.

If $D$ vertices die, then $Y^2\le D\sum_i D_i^2$. Cauchy--Schwarz
gives $\EE D\ge c n l/(g/h+n+l)\ge c' n$ for all sufficiently large
$R$ depending on $\delta$, since $g/h=o(R^d)$. Here $c'>0$ is
independent of $R,s$. Thus, taking $R=\lfloor\sqrt{\eta s}\rfloor$
for fixed $0<\eta<1$, \eqref{eq:meso} and the bounded second moments
give
\[
 \rho((1+2\eta)s)\le (1-c'/2)\rho(s)+C_{j,\eta}s^{-j}
 \qquad(j>0).
\]
Indeed the expected number of deaths of particles starting in the cube
at restart is twice the density drop times the cube volume. The bad
cubes cost less than any power by Cauchy--Schwarz. For a prescribed
$m$ choose $\eta$ small enough that $(1-c'/2)(1+2\eta)^m<1$
and take $j>m$. Iteration proves the claim.
\end{proof}
\section{A stopping estimate for two different walk speeds}\label{sec:stopping}

Let $t\ge2$, $0<\eta<1$ fixed, $s_0\le\eta t/2$, and
$\eta t\le u_1<\cdots<u_n\le t$. Choose arbitrary sites $z_i$ and probabilities $0<r_i\le1$.
At each observation a walker at $z_i$ registers a hit independently
with probability $r_i$, with fresh tests for every walker and time.
For a free $B$ path let $f(s,x)$ be its probability, starting at
$(s,x)$, of registering a hit at one of the indicated times
$u_i\ge s$. Write $w_i$ for $r_i$ times the probability, starting at $(u_i,z_i)$,
of missing all the later observations. The last hit gives
\begin{equation}\label{eq:last}
 f(s,x)=\sum_{u_i\ge s}w_i p_{b(u_i-s)}(x-z_i),\qquad
 H=\sum_x f(s_0,x)=\sum_i w_i .
\end{equation}
Only past observation times are removed from the sum. In particular
$f$ is left continuous in $s$ with a downward jump to its right at
each observation.

Now let $X$ have rate $a$, started at $(s_0,x)$. Define
\[
 W(x)=\sup_{\tau}\EE_{s_0,x}^{a} f(\tau,X_\tau),
 \qquad s_0\le\tau\le t,
\]
where $\tau$ runs over stopping times. If $a=b$ this equals $f(s_0,x)$.
With unequal rates a particle may increase its chance of a future
hit by choosing when to switch speeds. We need the loss to be
strictly smaller than a logarithm.

\begin{proposition}\label{prop:stop}
There is $\theta=\theta(a,b,d)\in(0,1)$ such that, with
$L=\log(2+t)$,
\begin{equation}\label{eq:stop}
 \|W\|_1\le C_\eta H L^{1-\theta},\qquad
 \|W\|_\infty\le C_\eta H L^{1-\theta}t^{-d/2}.
\end{equation}
The constants are independent of $n$, the times and the sites.
\end{proposition}

\begin{proof}
For a sufficiently small $c>0$ put
$r_v(y)=(1+v)^{-d/2}\exp(-c|y|/\sqrt{1+v})$.
We first verify the heat kernel interpolation
\begin{equation}\label{eq:inter}
 p_{bv}(y)\le C p_{av}(y)^\theta r_v(y)^{1-\theta}.
\end{equation}
In one coordinate the two directional Poisson means are $qv/(2d)$
for speed $q$. For $v>0$, tilting to mean $m=|y_j|$ costs
\[
 I_q(m)=m\operatorname{arsinh}(dm/(qv))
       -\sqrt{m^2+(qv/d)^2}+qv/d .
\]
The mass at the new mean is comparable to $(1+m+v)^{-1/2}$,
with constants depending on $q,d$. Indeed the tilted Poisson means
are $l+m,l$, where $2l+m=\sqrt{m^2+(qv/d)^2}$. The maximum point
mass of the larger Poisson variable gives the upper bound. Restrict the
smaller one to values within $2\sqrt{l+1}$ of its mean and use Stirling's
bounds for the required value of the larger one. If $l+m$ is bounded
take the smaller variable equal to zero.
Integrating the derivative $\operatorname{arsinh}(dm/(qv))$ from zero
shows $I_b\ge \min(1,a/b) I_a$ and
$I_b\ge c'\min(m^2/v,m)$. Choose $\theta<\min(1,a/b)$.
The remaining exponential dominates the spatial factor of $r_v$.
Multiplication over coordinates proves \eqref{eq:inter}, including
$v=0$ by inspection.

Replace $p_{b v}$ in \eqref{eq:last} by $p_{av}$ and by $r_v$ to
obtain $f_a$ and $g$. Hölder's inequality twice gives
\begin{equation}\label{eq:interpW}
 W(x)\le C f_a(s_0,x)^\theta
 \left(\EE^a_{s_0,x}\sup_{s_0\le s\le t} g(s,X_s)\right)^{1-\theta},
\end{equation}
because $f_a(s,X_s)$ is a supermartingale. More explicitly each
summand, kept up to its observation time and then set to zero,
is a conditional probability up to that time.

For one $u_i$ group the times by $1+u_i-s\in[h,2h]$, $h=1,2,4,\ldots$.
At the left endpoint $s_1$ of the resulting interval, conditional on
$X_{s_1}=y$, the expected supremum of $r_{u_i-s}(X_s-z_i)$ on this
interval is bounded by
\[
 C h^{-d/2}e^{-c'|y-z_i|/\sqrt h}.
\]
Indeed the maximal displacement in time $2h$ has a bounded exponential
moment after division by $\sqrt h$, at sufficiently small parameter.
This bound has $\ell^1$ norm at most $C$ as a function of $y$. Averaging
from $s_0$ keeps this norm bounded and gives supremum norm at most
$C_\eta t^{-d/2}$. If $h<\eta t/8$ use $s_1-s_0\ge\eta t/4$,
and otherwise use the displayed bound directly.
Summing over the $O(L)$ intervals and the sites with weights $w_i$,
then applying \eqref{eq:interpW} with Hölder in space, proves
\eqref{eq:stop}. Here $\|f_a(s_0,\cdot)\|_1=H$ and its supremum norm
is at most $C_\eta t^{-d/2}H$ by the time gap.
\end{proof}

The next consequence allows all stopping decisions to use the joint
history. Suppose that finitely many independent rate-$a$ paths start
at $x_j$ at time $s_0$ and are stopped at times $\tau_j\le t$ in
their joint filtration, possibly enlarged by independent data.
For $\lambda>0$ and $0\le u\le1$ we have
\begin{equation}\label{eq:joint}
 \EE\exp\left(\lambda u\sum_j f(\tau_j,X^j_{\tau_j})\right)
 \le \exp\left((e^\lambda-1)u\sum_j W(x_j)\right).
\end{equation}
On a finite time grid, let $V_j$ be the one-path optimal stopping
value process for reward $f$. Backward induction gives a nonnegative
supermartingale dominating this reward. The product of
$1+(e^\lambda-1)uV_j$, each stopped at its own grid time, is a
supermartingale by conditional independence of the next increments.
Use $e^{\lambda u f}\le1+(e^\lambda-1)u f$. For general times round
them up on finer grids containing all observation times. Right
continuity of the paths and the inclusion of every observation time
give convergence of the rewards, including stops exactly at an
observation. Each initial grid value is bounded by $W(x_j)$. This
proves \eqref{eq:joint}. The same inequality holds for a countable
family by taking finite subproducts and monotone limits.
\section{Suppressing the contribution of the remaining minority}
\label{sec:restart}

In this section $d\ge2$. Put
\[
 T=\begin{cases} t/\log t,&d=2,\\t,&d\ge3,\end{cases}
 \quad L=\log(2+t),\quad
 s_0=L^\gamma,\quad R=\lceil s_0^2\rceil ,
 \qquad 0<\gamma<\theta/(4d),
\]
where $\theta$ is from Proposition~\ref{prop:stop}.
All estimates below are for fixed initial laws, rates and positive
$\eta$, as $t\to\infty$.

\begin{lemma}\label{lem:restart}
Suppose a deterministic nonnegative weight $h$ satisfies
\begin{equation}\label{eq:weights}
 \|h\|_1\le C T L^{1-\theta},\qquad
 \|h\|_\infty\le C T L^{1-\theta}t^{-d/2}.
\end{equation}
Then for each fixed $K>0$,
\[
 \log\EE e^{K\langle h,A_{s_0}\rangle}=o(T)
\]
uniformly in $h$.
\end{lemma}

\begin{proof}
The key inequality is $R^d\|h\|_\infty=o(1)$. In dimension two the
strict saving $L^\theta$ in Proposition~\ref{prop:stop} gives precisely
the room needed here.

Call a free path long if its number $J$ of jumps up to $s_0$ exceeds
$R$. For each $x$, run a finite system retaining only short $B$ paths
originating within distance $R$ of $x$ and short $A$ paths originating
within distance $4R$ of $x$. Use maximum distance in this proof.
Let $U_x$ denote its final $A$ count at $x$. Then
\begin{equation}\label{eq:cut}
 A_{s_0}(x)\le U_x+
 \sum_{\text{long }A\text{ paths }i}
 \ind\{i\text{ visits the }2R\text{ box about }x\text{ by }s_0\}.
\end{equation}
Indeed, remove all omitted $B$ paths first, which can only increase
the $A$ count. All remaining $B$ paths lie in the $2R$ box. An $A$
path missing it has no effect. Restoring each omitted long $A$ path
which visits it changes the count by at most one. This comparison
may first be made with finitely many starting particles and then
passed to the limit.

For every $m>0$,
\begin{equation}\label{eq:small}
 \EE U_x\le C_m L^{-m}.
\end{equation}
To see this, retain all $A$ paths and first delete the $B$ paths
originating outside the $R$ box, irrespective of their jumps.
The mean increase at $x$ is bounded by summing \eqref{eq:disp}
over the deleted labels. This is $O_m(L^{-m})$.
Deleting long $B$ paths from inside the box costs in expectation
at most $CR^d\PP(\operatorname{Pois}(b s_0)>R)$.
Deleting $A$ paths can only decrease the resulting count.
Use Lemma~\ref{lem:rough} for the original mean at $s_0$.

The variables $U_x$ have uniformly bounded exponential moments by
free domination. In any one of $M=(8R+1)^d$ residue classes modulo
$8R+1$ in each coordinate they are independent. Hölder's inequality
among classes yields
\[
 \log\EE e^{2K\sum_x h(x)U_x}
 \le M^{-1}\sum_x\log\EE e^{2KMh(x)U_x}
 \le C_K\sum_x h(x)(\EE U_x)^{1/2}=o(T).
\]
For the last inequality use $2KM\|h\|_\infty\le1$ for large $t$ and
Cauchy--Schwarz, followed by \eqref{eq:small}.

The contribution of one long path started at $y$ to the weighted
error in \eqref{eq:cut} is at most
\[
 Q_y=\ind_{\{J>R\}}\sum_{j=0}^J
       \sum_{|x-y-S_j|_\infty\le2R} h(x),
\]
where $S_j$ is its displacement at jump $j$ and $S_0=0$.
For a common displacement sequence,
$\sum_y Q_y\le C R^d\|h\|_1(J+1)\ind_{\{J>R\}}$, while
$2K Q_y\le J+1$ for large $t$. Independence at time zero and
the Poisson generating function, or $1+u\le e^u$ for the sign law,
bound the log moment at $2K$ of the total error by
\[
 C_K R^d\|h\|_1
 \EE[(J+1)e^{J+1}\ind_{\{J>R\}}]=o(T),
 \qquad J\sim\operatorname{Pois}(a s_0).
\]
This proves the lemma by Cauchy--Schwarz.
\end{proof}

\begin{lemma}\label{lem:charge}
With $f,H$ as in \eqref{eq:last}, take $u\in[0,1]$ with $uH\le C T$
and let $h=u f(s_0,\cdot)$. For each fixed $K>0$,
\begin{equation}\label{eq:charge}
 \log\EE e^{-K\langle h,B_{s_0}\rangle}
 \le -K\delta uH+o(T)
\end{equation}
uniformly over all choices.
\end{lemma}

\begin{proof}
We have $\|h\|_1=uH$, $\|h\|_\infty\le C_\eta Tt^{-d/2}=o(1)$.
Put $g(x)=\sum_{y\sim x}|h(y)-h(x)|$.
The time gap gives $\|g\|_1\le C_\eta T/\sqrt t$ and
$\|g\|_\infty\le C_\eta Tt^{-(d+1)/2}$. Indeed, in one coordinate
the walk kernel is symmetric unimodal, so the $\ell^1$ norm of a
unit difference is twice the value at zero. One may see unimodality
by approximating the walk with lazy symmetric steps and convolving
symmetric unimodal sequences. Use the product kernel for the first
bound and split the semigroup into halves for the second.

Since $-B_{s_0}\le\xi_{s_0}$, start with $\langle h,\xi_0\rangle$.
Its mean is $-\delta uH$ and the log moment of its centered version
at any fixed parameter is $O(\sum h(x)^2)=o(T)$, by independence.
Each actual jump of either colour changes this statistic by at most
$g$ at its departure site, even at annihilation. Bound the total
absolute change by the sum along all free walks. For one such
walk starting at $y$ put $Q_y=\sum_{j<J}g(y+S_j)$ with $J$ the
number of jumps by $s_0$. Then
$\sum_y Q_y=J\|g\|_1$ for common displacements and
$Q_y\le J\|g\|_\infty$. As in Lemma~\ref{lem:restart}, the log moment
of the total at a fixed positive parameter $K'$ is at most
\[
 C_{K'}\|g\|_1\EE[J e^{K'J\|g\|_\infty}]
 \le C_{K'}s_0\|g\|_1=o(T).
\]
Combining by Cauchy--Schwarz proves \eqref{eq:charge}.
\end{proof}
\section{The upper bound by moving traps}\label{sec:upper}

Fix $d\ge2$ and retain the notation of Sections~\ref{sec:stopping}
and~\ref{sec:restart}. We compare occupancy along any prescribed
path to the number of distinct free walkers hitting it. The issue is
that a $B$ which would have hit the path can have been killed earlier
by an $A$ anywhere in space.

\begin{proposition}\label{prop:avoid}
For each fixed $\eta>0$, $0<\eps<1$ and $M>0$, uniformly over all
finite observations as in \eqref{eq:last},
\begin{equation}\label{eq:avoid}
 \log\EE\!\left[A_{s_0}(0)\prod_i(1-r_i)^{B_{u_i}(z_i)}\right]
 \le -(1-\eps)\delta\min(H,MT)+o(T).
\end{equation}
\end{proposition}

\begin{proof}
Set $u=\min(1,MT/H)$. Continue the free paths of the particles
present at $s_0$ after their possible deaths. Assign independent tests as in Section~\ref{sec:stopping}, including
tests on free continuations after death. Let $N$ be the number
of distinct $B$ paths registering a hit and $D$ the number
doing so after their death, counting just the hits strictly after
death. A death at any specified observation time has probability zero.
The product in \eqref{eq:avoid}, with $0^0=1$, is the conditional
probability that no live $B$ registers a hit. On this event $N=D$. For $K>0$,
conditional independence at restart and Lemma~\ref{lem:charge} yield
\begin{align}
 \EE e^{-KuN}
 &\le\EE\exp\left(-(1-e^{-K})u\langle f(s_0,\cdot),B_{s_0}\rangle\right)
 \nonumber\\
 &\le\exp\left(-(1-e^{-K})\delta uH+o(T)\right).
 \label{eq:free}
\end{align}
Here $1-e^{-Ku}\ge u(1-e^{-K})$.

We claim that
\begin{equation}\label{eq:ghost}
 \log\EE e^{KuD}=o(T)\qquad\text{for every fixed }K>0.
\end{equation}
Reveal the actual paths up to death or time $t$. From each death
position and time one may append an independent fresh $B$ path.
This gives the same free continuation law, since the death rule never
examines any future increments. Thus, conditionally on actual histories,
the indicators contributing to $D$ are independent with probabilities
$f(s,x)$ at deaths $(s,x)$. The conditional exponential moment is at most
\[
 \exp\left((e^K-1)u\sum_{\text{deaths }(s,x)}f(s,x)\right).
\]
Each such point is also the stopping position of a distinct $A$.
For finite $\kappa$ the stopping decision uses the actual reaction
clocks, independent of the auxiliary tests. For $\kappa=\infty$ it
uses the jump and priority rules.
Extend the sum to all $A$ labels present at restart, stopping any
survivor at $t$. Given the restart data, apply \eqref{eq:joint}
to their rate-$a$ paths, allowing all $B$ paths as auxiliary data.
The resulting conditional bound is
\[
 \exp\left(C_K u\langle W,A_{s_0}\rangle\right).
\]
These conditioning steps can equally be made first for finitely many
particles. On the lattice one can sample the post-death paths
independently after the construction, since every finite set of free
path segments up to death has the finite-system limit.
For the stopping bound use finite subproducts as in \eqref{eq:joint}.
Proposition~\ref{prop:stop} gives \eqref{eq:weights} for $uW$, since
$uH\le MT$. Lemma~\ref{lem:restart} now proves \eqref{eq:ghost}.

Bound $A_{s_0}(0)$ times the indicator of no live hit by
$A_{s_0}(0)e^{-KuN}e^{KuD}$. Use Hölder with exponent $p>1$
on the negative exponential, and $2p/(p-1)$ on each other factor.
By \eqref{eq:free}, \eqref{eq:ghost} and free domination, its log
expectation is at most
\[
 -p^{-1}(1-e^{-pK})\delta uH+o(T).
\]
Choose $p$ close to one, then $K$ large.
\end{proof}

Write
\[
 \cC_b(z;I)=\sum_y\PP_y^b(Y\text{ registers a hit on }z\text{ in }I),
\]
where $Y$ is a free walk started at time zero. In continuous time
a hit means contact for $\kappa=\infty$, or a ring of an independent
rate-$\kappa$ clock during contact for $\kappa<\infty$. By invariance of
counting measure this quantity depends only on the target path on $I$,
up to translation in space and time. For a path with finitely many jumps,
$\cC_b(z;I)$ is finite on bounded intervals, by counting initial
contacts and contacts at jumps of either path.

On $I=[\eta t,t]$ take nested uniform grids of mesh $\Delta u$ including
both endpoints. Use $r_i=1$ for instantaneous reaction, and
$r_i=1-e^{-\kappa\Delta u}$ otherwise. For instantaneous reaction a
contact is detected on sufficiently fine grids by right continuity.
For finite reaction the integrated hazard is the limit of Riemann
sums. Hence $H\to\cC_b(z;I)$ by domination by the continuous contact
probability. In \eqref{eq:avoid} the product converges to
\[
 \cP(z)=
 \begin{cases}
 \ind_{\{B_s(z_s)=0\text{ for all }s\in I\}},&\kappa=\infty,\\
 \exp(-\kappa\int_I B_s(z_s)\dd s),&\kappa<\infty.
 \end{cases}
\]
For finite $\kappa$ the grid tests integrate to the product of the
survival factors of the individual target pairs, hence to the displayed
exponential. Local histories have finitely many jumps on compact
intervals.
Thus \eqref{eq:avoid} also holds with $\cP(z)$ and $\cC_b(z;I)$.
Uniformity in the number of observations is essential here.

By translation invariance $\rho(t)$ is the expected number of $A$
labels present at the origin at $s_0$ which survive to $t$.
Fix one candidate and condition on its free future path $Z$.
If it survives, deleting it changes none of the other histories.
For instantaneous reaction no live $B$ in the deleted system can then
meet $Z$. At jumps, occupancy is always read after cancellation. In particular, when an arriving $B$ kills a different
resident, it disappears and that death is unchanged by deletion.
For finite reaction use independent clocks for each target pair.
The conditional probability of no effective ring
with the deleted label in $I$ is precisely $\cP(Z)$ evaluated in the
deleted system, since its own pair clocks are independent of that
system. Either way this gives an upper bound on conditional survival.
Adding an independent replacement $A$ at the same restart point
can only reduce the set of live $B$ labels, increasing $\cP(Z)$.
The replacement system has the original conditional law given the
restart data, independently of $Z$. Summing over candidate labels and
using \eqref{eq:avoid} gives
\begin{equation}\label{eq:comparison}
 \rho(t)\le e^{o(T)}
 \left(\EE^a_0 e^{-(1-\eps)\delta\cC_b(Z;[0,(1-\eta)t])}
       +e^{-(1-\eps)\delta MT}\right).
\end{equation}
The shifted interval uses independent increments of $Z$.

For an independent Poisson field of rate-$b$ traps of intensity $v$,
the probability, averaged over the field and the rate-$a$ target, of
surviving until $r$ with reaction parameter $\kappa$ is exactly
\[
 S_v(r)=\EE_0^a e^{-v\cC_b(Z;[0,r])}.
\]
By concavity of the power $1-\eps$, $S_{(1-\eps)\delta}(r)
\le S_\delta(r)^{1-\eps}$. Theorem~1.1 of~\cite{DGRS} gives the
logarithmic equivalent of $S_\delta$. Taking $M$ large, then letting
$\eta,\eps$ tend to zero in \eqref{eq:comparison}, yields
\begin{equation}\label{eq:upper}
 \liminf_{t\to\infty}\frac{-\log\rho(t)}{T}
 \ge \begin{cases}
 \pi b\delta,& d=2,\\
 \lambda_d(a,b,\kappa,\delta),& d\ge3.
 \end{cases}
\end{equation}
\section{Survival among the majority particles}\label{sec:lower}

We prove the matching lower estimate for $d\ge2$. A first waiting
interval lets the majority approach its excess density. Starting from
time zero with all free majority walks would instead charge the full
initial density.

\subsection{An initial clearing}

Fix $S>0$. Let $R=R(t)\to\infty$ and $Q_R=\{x:|x|_\infty\le R\}$.
Require that $Q_{3R}$ initially contain no $B$, that the origin have
exactly one $A$, and that this central $A$ stay still through time $S$.
The cost is a factor at least $\exp(-C R^d-aS)$ for either initial law.
Require also that no outside free $B$ enters $Q_{2R}$ by $S$.
This last event has conditional probability $1-o(1)$ by the Poisson
tail for displacements in fixed time. The central particle, which we
tag, survives this interval, and $Q_{2R}$ contains no $B$ at time $S$.

For all $x\notin Q_{2R}$ we have uniformly
\begin{equation}\label{eq:localB}
 \EE[B_S(x)\mid\text{conditions}]\le\delta+\rho(S)+o(1).
\end{equation}
Indeed, first omit the last condition and delete the stationary tag
for an upper bound. Off the origin the imposed initial law couples
to the original one by suppressing interior $B$ particles and, for
signs, putting $A$ particles in their place. Both changes can only
decrease $B$. At the origin the deletion leaves a vacant site.
Relative to the original system this single-site change can increase
the expected $B$ count at $x$ by at most $C e^{-cR/\sqrt{1+S}}$
by \eqref{eq:disp}, deleting the old labels one at a time.
Reinstating the last condition increases the upper bound by a factor
at most $1+o(1)$. This reasoning also applies to spatially varying
product laws, with the corresponding unconditioned mean in place
of $\delta+\rho(S)$.

\subsection{The transient dimensions}

Let $d\ge3$ and take $R=\lceil\log^2 t\rceil$. Given the tag path $z$
after $S$, let $h_y(z)$ be the probability that a free rate-$b$
walker from $y$ registers a hit on $z$ within time $t$, with the same
reaction rule as in Section~\ref{sec:upper}. It suffices to require
no such hit by any free continuation from time $S$, even extending
the time horizon from $t$ to $S+t$. For finite reaction this excludes
a ring in any opposite pair involving the tag during joint occupancy
of the free paths. For immediate reaction it excludes any such
contact. Fresh free walks and pair clocks make these avoidance events
independent given the path and the counts at $S$. Jensen's inequality
therefore gives the conditional lower bound
\begin{equation}\label{eq:jensen}
 \exp\left(-\sum_{y\notin Q_{2R}}
 \EE[B_S(y)\mid\text{conditions}]\big[-\log(1-h_y(z))\big]\right).
\end{equation}

Restrict the target to at most $J$ jumps per successive block of
fixed length $l$. Uniformly over these paths,
$\sup_{y\notin Q_{2R}}h_y(z)=o(1)$. Indeed on a fixed initial interval
$[0,U]$ the target stays in a fixed box, which a walk from outside
$Q_{2R}$ is unlikely to reach. After $U$ count contacts at $U$ and
entries at jumps of the two walkers. The heat kernel bound gives
\[
 C(1+U)^{-d/2}
 +C\int_U^\infty (1+s)^{-d/2}\dd s
 +C\sum_{s>U:\ z\ {\rm jumps}}(1+s)^{-d/2}
 \le C_{J,l}(1+U)^{1-d/2}.
\]
Thus the sum of logarithms in \eqref{eq:jensen} is at most
$(1+o(1))\cC_b(z;[0,t])$. Fix $v>\delta$ and choose $S$ large so
that $\delta+\rho(S)<v$. The cost of the initial clearing is $e^{-o(t)}$.
Using subadditivity of $\cC_b$ over adjacent intervals and translation
invariance on each block, we obtain
\[
 \rho(S+t)\ge e^{-o(t)}
 \left(\EE_0^a\big[e^{-v\cC_b(Z;[0,l])}
             \ind_{\{\#\text{ jumps in }[0,l]\le J\}}\big]\right)^{\lceil t/l\rceil}.
\]
Here we use the expected number of survivors from the origin,
and extend a last incomplete block. First let $t\to\infty$, then
$J\to\infty$ and $l\to\infty$. The resulting upper bound on the
logarithmic rate is $\lambda_d(a,b,\kappa,v)$. Jensen's inequality
gives $S_v(l)\ge S_\delta(l)^{v/\delta}$, so sending $v\downarrow\delta$
proves the desired lower estimate.

\subsection{Dimension two}

Take $R=\lceil\log^2 t\rceil$ and confine the tag after $S$ to $Q_R$
for time $t$. This has probability at least $\exp(-Ct/R^2)$,
as seen by testing the killed walk semigroup against its product
cosine eigenfunction with maximum one at zero. Both confinement
and clearing cost $e^{-o(t/\log t)}$. In \eqref{eq:jensen} replace
$h_y(z)$ by $q_t(y)=\PP_y^b(\tau_{Q_R}\le t)$ for entrance time
$\tau_{Q_R}$. It suffices to show
\begin{equation}\label{eq:disk}
 \sum_{y\notin Q_{2R}}-\log(1-q_t(y))
 \le(\pi b+o(1))\,\frac{t}{\log t}.
\end{equation}

For any fixed $\epsilon>0$ the strong Markov property at entrance
gives
\[
 q_t(y)\inf_{x\in Q_R}\int_0^{\epsilon t}p_{bs}(x)\dd s
 \le\int_0^{(1+\epsilon)t}p_{bs}(y)\dd s .
\]
The infimum is at least $(1-o(1))\log t/(\pi b)$ by the local
central limit theorem integrated from $\log^6 t$ to $\epsilon t$.
Summing gives the required bound for the sum of $q_t$ after
$\epsilon\downarrow0$. For $|y|_\infty\ge\sqrt t/\log^2 t$ the
right side is $O_\epsilon(\log\log t)$ by
$p_{bs}(y)\le C(1+s)^{-1}\exp(-c |y|/\sqrt{1+s})$, as in the proof
of \eqref{eq:inter}. Thus the logarithms there equal
$(1+o(1))q_t(y)$ uniformly. At the other sites outside $Q_{2R}$,
one coordinate can avoid the central interval with probability
at least $c/\sqrt t$ by the reflection principle. Their total
logarithmic cost is $O(t/\log^3 t)$, proving \eqref{eq:disk}.
Now take $t\to\infty$ and then $S\to\infty$ in \eqref{eq:jensen}.
\section{The one-dimensional upper bound}\label{sec:line}

We show that for $d=1$ and $t$ sufficiently large,
\begin{equation}\label{eq:lineupper}
 \rho(t)\le e^{-c\delta^2\sqrt t}.
\end{equation}
Here and below $c$ may depend on $a,b,\kappa$ and a common upper
bound for the initial intensities. The threshold for $t$ may depend
on the initial law. The argument uses the order of sites on the line.
With finite reaction rates a crossing need not cause a reaction. We
first show that enough crossings last long enough to be detected.

\subsection{First contacts with a moving particle}

Let $Z$ be a rate-$a$ walk from zero. Set $n=\lceil\sqrt t\rceil$,
$I_+=[n,2n]\cap\mathbb Z$, $I_-=-I_+$ and
$J=[-Mn,Mn]\cap\mathbb Z$ with $M$ a sufficiently large fixed integer.
Take $\lambda=\min(1,\kappa)>0$. Given $Z$, a free walker of rate $b$
from $y\in I_+\cup I_-$ undergoes the following test. Its first
contact with $Z$ must precede both its exit from $J$ and time $t/2$
(allowing equality at $t/2$). From then until either walker next jumps
or time $t/2$ is reached, require a ring of a rate-$\lambda$ clock.
Write $h_y(Z)$ for the conditional probability of passing this test.

\begin{lemma}\label{lem:cross}
With probability at least $1-e^{-cn}$ over $Z$, one of the two
intervals $I_\pm$ has $\sum_{y\in I_\pm} h_y(Z)\ge cn$.
\end{lemma}

\begin{proof}
On either side put unit mass of independent walk law at each starting
site. For a fixed path $Z$ let $F(s)$ denote the mass having its first
contact by time $s$ before leaving $J$. If $Z_{t/2}\ge0$, a fixed
positive fraction of the mass from $I_+$ must have made such a contact
by $t/2$. Indeed the probability of staying in $J$ and ending strictly
negative is bounded below uniformly in the initial site by the central
limit theorem and a maximal displacement bound. Two nearest-neighbour
paths with reversed order must have met, since simultaneous jumps have
probability zero. When $Z_{t/2}<0$ use $I_-$.

For each side let $Y_s$ be the mass in contact awaiting the first
ring, with the test still running. We have $Y_s\le1$ by domination by
the free walk field started from counting measure. Up to $t/2$,
\[
 Y_s=F(s)-(b+\lambda)\int_0^s Y_r\dd r
              -\int_0^s Y_{r-}\dd N_r ,
\]
where $N$ counts jumps of $Z$. Indeed a jump of the target discards
all pending mass, and first contacts caused by that jump enter through
$F$. The process $Y$ depends only on the target up to the current time.
The Poisson exponential martingale and $e^u-1\le(e-1)u$ for
$0\le u\le1$ imply
\[
 \PP\!\left(\int_0^{t/2}Y_{s-}\dd N_s>
 a(e-1)\int_0^{t/2}Y_s\dd s+v\right)\le e^{-v}.
\]
Choose $v$ a sufficiently small constant times $n$ and apply the bound
on both sides. Since $Y_{t/2}\le1$, on the side with $F(t/2)\ge cn$
we obtain $\sum h_y(Z)=\lambda\int_0^{t/2}Y_s\dd s\ge c'n$.
\end{proof}

\subsection{The number of potential reactions}

Restart the system at fixed time $S$ so large that
$\rho(S)\le\epsilon\delta$, with $\epsilon$ small enough below.
Translate the time origin to the restart for the tests. As in
Section~\ref{sec:upper}, consider a candidate $A$ at zero with future
path $Z$, delete it and then restore an independent replacement.
Use the original candidate's independent pair clocks against all free
$B$ continuations, thinning to rate $\lambda$ for the test. For
instantaneous reaction use independent tests. On survival, every
tested $B$ that passes must have died in the deleted system by the time
of the test ring. In particular it must have died in $J$, since it
remains there until the ring. Each such death requires a distinct
other $A$ whose free path visits $J$. Adding the replacement leaves
the free tests unchanged and can only increase this last count.
Thus we can estimate the necessary inequality between these two counts
in an ordinary restart system independent of $Z$.

For any fixed weights $0\le h_y\le1$ on an interval of length at most
$3n$, the sum of either species at time $S$ with these weights differs
from its mean by more than $r$ with probability at most
\begin{equation}\label{eq:lineconc}
 2e^{-c\min(r^2/n,r)}+e^{-n},\qquad r\ge1 ,
\end{equation}
for all sufficiently large $n$. Truncate to starting sites within
distance $n$ and use \eqref{eq:bounded}. The truncation error in
expectation and in probability is at most $e^{-2n}$ by the fixed-time
Poisson version of \eqref{eq:disp}. In particular the constant in
\eqref{eq:lineconc} is independent of the choice of $S$.

For a target path as in Lemma~\ref{lem:cross}, use these
weights on the indicated interval. Since $\EE B_S(y)\ge\delta$,
the conditional mean number of passing paths, given the restart
configuration and target, is at least $c\delta n$ except with probability
$O(e^{-c'\delta^2 n})$. The tests of distinct free $B$ paths are
independent given these data. A Chernoff bound gives at least
$c_0\delta n$ passing paths outside an event of the same order.

For $A$ paths partition the restart line into intervals
$[jn,(j+1)n)$, $j\in\mathbb Z$. From the $j$th interval the
probability of visiting $J$ by $t/2$ is at most $C_M e^{-c|j|}$ by
\eqref{eq:disp} for a single free walker. For $|j|\le n$ the
$A$ counts in these intervals are at most
$2\epsilon\delta n(1+|j|)$ simultaneously except with probability
$O(e^{-c_\epsilon\delta^2 n})$, by \eqref{eq:lineconc}.
For $|j|>n$ the expected total number visiting is $O(ne^{-cn})$.
On this event for the counts, the conditional mean from the retained intervals is at most
$C_M'\epsilon\delta n$. Fix $\epsilon$ independently of the bias so this is less than
$c_0\delta n/4$ and apply the upper Chernoff bound. Except with
probability $O(e^{-c'\delta^2 n})$ the number of visiting $A$ paths
is strictly less than the number of passing $B$ paths.

Finally multiply the exceptional-event indicator by the number
$A_S(0)$ of candidates and use Cauchy--Schwarz and free domination.
This proves \eqref{eq:lineupper}, since survival up to $S+t$ requires
survival up to $S+t/2$, and $S$ is fixed.
\section{Initial fluctuations on the line}\label{sec:tilt}

Set
\[
 q(y)=\PP_y\left(\min_{0\le s\le1}|W_s|=0\right)
     =2\Phi(-|y|/\sqrt b),
 \qquad \ell(y)=-\log(1-q(y)),
\]
where $W$ is Brownian motion with variance parameter $b$ and $\Phi$
is the standard normal distribution function. A free Poisson field
of density $\delta$ charges $\delta q(y)$ per location in the scaled
coordinate $y=x/\sqrt t$. The reacting system permits a strictly
cheaper local choice.

\subsection{A spatial change of initial intensities}

For Poisson initial data choose bounded, strictly positive piecewise
constant profiles $\alpha',\beta'$ which equal $\alpha,\beta$
off a compact interval, with finitely many jumps and
$\alpha'(y)\le\beta'(y)$. Put
$D(u\mid v)=u\log(u/v)-u+v$. We claim
\begin{align}
 \limsup_{t\to\infty}\frac{-\log\rho(t)}{\sqrt t}
 \le \int_{\R}\big[&D(\alpha'(y)\mid\alpha)+D(\beta'(y)\mid\beta)
 \nonumber\\
 &+(\beta'(y)-\alpha'(y))\ell(y)\big]\dd y.
 \label{eq:tilt}
\end{align}

Use the product law with parameters $\alpha'(x/\sqrt t)$ and
$\beta'(x/\sqrt t)$. At fixed time $S$, the unconditioned expected
$B$ count at $\lfloor y\sqrt t\rfloor$ converges, away from jumps of
the profiles, to the corresponding homogeneous mean at $S$.
Indeed a growing box about this site has constant parameters,
and \eqref{eq:disp} makes the error negligible. These homogeneous
means tend to $\beta'(y)-\alpha'(y)$ as $S\to\infty$.
For strict inequality use Lemma~\ref{lem:rough}. At equality one
may add a small positive intensity of $B$, apply the strict case
and let the added intensity decrease to zero by monotonicity.

Take $R=\lceil t^{1/3}\rceil$ in the initial clearing of
Section~\ref{sec:lower} under the tilted law. Confine the tag to
$Q_R$ in the next time interval of length $t$. These costs are
$e^{-o(\sqrt t)}$. To account for the change of measure let $L_t$
be the log density of the tilted initial law with respect to the
original law. Its expectation under the tilt divided by $\sqrt t$
tends to the integral of the two entropy terms in \eqref{eq:tilt}.
Conditioning on the initial clearing changes this expectation by
$o(\sqrt t)$. Indeed the restrictions in $Q_{3R}$ change it by
$O(R)$ by the explicit Poisson log density and independence.
The outside restriction has probability $1-o(1)$, and the outside
log density has variance $O(\sqrt t)$, so Cauchy--Schwarz applies.

For $|x|>2R$ write $q_t(x)=\PP_x^b(\tau_{Q_R}\le t)$.
Jensen's inequality as in \eqref{eq:jensen}, now applied to the
logarithm including $-L_t$, bounds the remaining cost by the
conditional expectation of $L_t$ plus
\[
 \sum_{|x|>2R}\EE[B_S(x)\mid\text{conditions}]
                [-\log(1-q_t(x))].
\]
For fixed $y\ne0$, $q_t(\lfloor y\sqrt t\rfloor)\to q(y)$ by
the invariance principle. The logarithms in scaled coordinates
are bounded by an integrable function independent of $t$.
For the near part, reflection at the closest endpoint and the local
central limit theorem give
\[
 1-q_t(x)\ge c\min(1,(|x|-R)/\sqrt t).
\]
For $|x|\ge C\sqrt t$ use $q_t(x)\le C e^{-c|x|/\sqrt t}$.
Thus after division by $\sqrt t$, \eqref{eq:localB} and dominated
convergence bound the last sum by the integral of the homogeneous
means at $S$ times $\ell$. Sending $S\to\infty$ proves
\eqref{eq:tilt}. In particular the same proof with no tilt gives
a finite upper bound on the logarithmic rate for the sign law.

The pointwise minimizer in \eqref{eq:tilt} is
$(\alpha/(1-q),\beta(1-q))$ if $1-q\ge\sqrt{\alpha/\beta}$,
and $(\sqrt{\alpha\beta},\sqrt{\alpha\beta})$ otherwise.
This follows by differentiation of the strictly convex cost on the
half-plane and on its boundary. Approximate the minimizer on bounded
intervals by step functions with values on the same half-plane, and
use the original intensities on the tails. The parameters stay in a
compact subset of $(0,\infty)$ and $\ell$ is integrable. Consequently
\begin{equation}\label{eq:cost}
 \limsup_{t\to\infty}\frac{-\log\rho(t)}{\sqrt t}
 \le \int_{\R}
 \begin{cases}
 \displaystyle\beta q(y)-\frac{\alpha q(y)}{1-q(y)},
      &1-q(y)\ge\sqrt{\alpha/\beta},\\[3pt]
 (\sqrt\beta-\sqrt\alpha)^2,&1-q(y)<\sqrt{\alpha/\beta}
 \end{cases}\dd y .
\end{equation}
Write $\gamma=\min\{\alpha,2\sqrt\alpha(\sqrt\beta-\sqrt\alpha)\}$.
The integrand is at most $\delta q-\gamma q^2$. On the first branch
the saving over $\delta q$ is $\alpha q^2/(1-q)$. On the second
branch use concavity of $\delta q-\gamma q^2$ in $q$. At the left
endpoint the two branches agree, and at $q=1$ we have
$\delta-\gamma\ge(\sqrt\beta-\sqrt\alpha)^2$.

For the two required integrals put $\phi=\Phi'$ and
$\overline\Phi=1-\Phi$. Direct integration gives
$\int_{\R}q(y)\dd y=\sqrt{8b/\pi}$. Integration by parts twice gives
\[
 \int_{\R}q(y)^2\dd y
 =16\sqrt b\int_0^\infty u\phi(u)\overline\Phi(u)\dd u
 =16\sqrt b\left(\frac{\phi(0)}{2}-\int_0^\infty\phi(u)^2\dd u\right)
 =(2-\sqrt2)\sqrt{8b/\pi}.
\]
Together with \eqref{eq:trap} this proves \eqref{eq:strict}.
For $\beta=2\alpha$ we have $\gamma/\delta=2(\sqrt2-1)$, giving
$1-2(2-\sqrt2)(\sqrt2-1)=9-6\sqrt2$.

\subsection{A certified bound for a two-to-one intensity ratio}

When $\beta=2\alpha$ the integral in \eqref{eq:cost} yields the
stronger estimate
\[
 \limsup_{t\to\infty}\frac{\log\rho(t)}{\log S_\delta(t)}
 \le R < 0.3770618 .
\]
Here $R$ is the ratio of the integral to $\delta\sqrt{8b/\pi}$.
Rescaling the intensities and space gives $\beta=b=1$ and
$\alpha=1/2$ in this ratio. With $A=\sqrt{2/\pi}$ and
$p(y)=A\int_0^y e^{-x^2/2}\dd x$, we have
\[
 R=\frac2A\int_0^\infty F(p(y))\dd y,\qquad
 F(p)=
 \begin{cases}
 \tfrac32-\sqrt2,&0\le p\le1/\sqrt2,\\
 \tfrac32-p-\tfrac1{2p},&1/\sqrt2<p\le1.
 \end{cases}
\]
The formulas agree in value and first derivative at $1/\sqrt2$.
We have $|F'|\le1/2$, $|F''|\le2\sqrt2$ on the two open pieces
and $|p'|,|p''|\le1$. Thus the derivative of $F\circ p$ is
Lipschitz with constant $4$. The trapezoid rule on $[0,8]$ with
step $h=2^{-13}$ has error at most $32h^2/12$ by integration
of the linear interpolation error. Beyond $8$, the integral is
bounded by $\int_8^\infty\overline\Phi(y)\dd y\le\phi(8)<10^{-13}$.

For completeness, the accompanying \texttt{cost.py} evaluates
the trapezoid sum using integer intervals. At each node the
partial sums through degrees $125$ and $124$ in $y^2/2$ bound
$p(y)$ from below and above, respectively, in
\[
 p(y)=Ay\sum_{j=0}^\infty
             \frac{(-y^2/2)^j}{j!\,(2j+1)}.
\]
These inequalities follow by integrating the Taylor remainder
for the exponential. Use Horner evaluation with outward rounding
to multiples of $10^{-36}$, then use monotonicity of $F$.
To bound $A$ use the alternating series for both arctangents in
$\pi=16\arctan(1/5)-4\arctan(1/239)$ and integer square roots.
Including both analytic errors gives
$0.3770615<R<0.3770618$. The lower endpoint here bounds the
integral ratio only.

\subsection{The dependence on the initial bias}

A direct change of measure gives the order in \eqref{eq:order}
before we turn to the exact coefficient. For Poisson laws assume the intensities stay
in a fixed compact subinterval of $(0,\infty)$. For the sign law
take $p$ close to $1/2$. We prove
\begin{equation}\label{eq:bias}
 \limsup_{t\to\infty}\frac{-\log\rho(t)}{\sqrt t}\le C\delta^2.
\end{equation}
Set $n=\lceil\sqrt t\rceil$, fix a large integer $M$ and interchange
the initial species laws on $[-Mn,Mn]$ only. Keep the jump rates
attached to the species. Denote this product law by $\widetilde{\PP}$.
Under the homogeneous swapped initial law the mean $B$ count tends
to zero by Lemma~\ref{lem:rough} with the species interchanged.
Choose $S$ so large that this mean is at most $\epsilon\delta$,
and the original homogeneous mean $B$ count at $S$ is at most
$2\delta$.

Throughout the line the tilted $B$ mean at $S$ is at most $2\delta$
by monotonicity. Within the swapped interval the sum of the differences
of the means from those of the homogeneous swapped process, for either
species, is $O_S(1)$ by \eqref{eq:disp} summed over outside sites
and inside endpoints. Thus at time $S$ the central half of the
interval contains at least $\delta Mn-O_S(1)$ particles of type $A$
in expectation, while the entire interval contains at most
$\epsilon\delta(2Mn+1)+O_S(1)$ particles of type $B$ in expectation.

Each central $A$ has probability at least $3/4$ of staying within
the interval for time $t$ on its free continuation, for large $M$.
The expected number of outside $B$ particles at restart whose free
paths visit the interval in that time is at most $C\delta n$,
by summing the maximal displacement probabilities. Each death of a
confined central $A$ costs one such visitor or one initial insider.
Choose $\epsilon$ small and $M$ large, independently of $\delta$.
Under $\widetilde{\PP}$ the expected $A$ count in $[-Mn,Mn]$ at $S+t$
is at least $c\delta n$ for all sufficiently large $t$.

Write $Z$ for this count and $L=d\widetilde{\PP}/d\PP$.
The one-site second moment of the likelihood ratio is
$1+\delta^2/(p(1-p))$ for signs and
$\exp(\delta^2(\alpha^{-1}+\beta^{-1}))$ for Poisson counts. Hence $\EE L^2\le e^{C M n\delta^2}$.
Under the original law $\EE Z^3\le C_M n^3$ by free domination and
$\EE Z=(2Mn+1)\rho(S+t)$. Applying Cauchy--Schwarz twice yields
\[
 c\delta n\le\EE[LZ]\le(\EE L^2)^{1/2}
              (\EE Z)^{1/4}(\EE Z^3)^{1/4}.
\]
For each fixed $\delta>0$ the logarithms of the polynomial factors
and of $\delta$ disappear on division by $\sqrt t$ and passage to
the time limit. The remaining constant in \eqref{eq:bias} is
independent of $\delta$ in the stated range. Together with
\eqref{eq:lineupper} this proves \eqref{eq:order}.

\section{The exact coefficient near balance on the line}\label{sec:small}

For a small excess $\delta$, a diffusive interval contains order
$\delta\sqrt t$ excess particles. Changing its initial charge by this
amount has a logarithmic cost of order $\delta^2\sqrt t$. After the
initial local reactions, changing the trajectories of a positive
fraction of the remaining particles is more expensive. We now
justify this distinction and identify the exact cost in the iterated
limit of long time followed by small excess.

Write $\Psi(z)=az_+-bz_-$ with $z_\pm=\max(\pm z,0)$.
For $f\in L^2(\R)$ write $u^f$ for the solution
\begin{equation}\label{eq:flow}
 \partial_s u=\tfrac12\partial_{xx}\Psi(u),\qquad u(0,x)=f(x)-1 .
\end{equation}
The solution class and its uniqueness are specified below. Define
\begin{equation}\label{eq:action}
 I(a,b)=\inf\left\{\frac12\int_{\R} f^2\dd x:
                \sup_{x\in\R} u^f(1,x)>0\right\}.
\end{equation}
The two-phase diffusion in \eqref{eq:flow} also occurs in the
fluctuation limit in~\cite{Qiu}. Here it is driven by a deterministic
perturbation of the mean, selected by the probability cost of
survival.

\begin{theorem}\label{th:small}
On the line, let $\delta\downarrow0$ with the initial charge variance
$\sigma_\delta^2$ tending to $\sigma^2\in(0,\infty)$. This variance
is $\alpha+\beta$ for Poisson counts and $1-\delta^2$ for signs.
For fixed $a,b>0$ and $\kappa\in(0,\infty]$,
\begin{equation}\label{eq:exact}
 \lim_{\delta\downarrow0}\liminf_{t\to\infty}
     \frac{-\log\rho(t)}{\delta^2\sqrt t}
 =
 \lim_{\delta\downarrow0}\limsup_{t\to\infty}
     \frac{-\log\rho(t)}{\delta^2\sqrt t}
 =\frac{I(a,b)}{\sigma^2}.
\end{equation}
Here $0<I(a,b)<\infty$, and $I(a,a)=\sqrt{\pi a}$.
\end{theorem}

In particular the answer at equal speeds and unit variance is
$\sqrt{\pi a}$, independently of the reaction parameter. The two
inner limits in \eqref{eq:exact} are taken as lower and upper limits
separately. For instantaneous reaction we will show in
Theorem~\ref{th:fixed} that the inner limit exists at fixed bias.
For Poisson counts and equal jump rates Theorem~\ref{th:finite}
proves the same assertion for every positive reaction rate.

\subsection{The deterministic flow}

Set $V(v)=\Psi(v-1)+b$, with slopes between
$m=\min(a,b)>0$ and $M=\max(a,b)$ and $V(0)=0$.
The equation for $v=u+1$ is $v_s=\tfrac12(V(v))_{xx}$.
Use the weight $\omega(x)=\exp(-\sqrt{1+x^2})$ and
$G(x)=e^{-|x|}/2$, the kernel of $(1-\partial_{xx})^{-1}$.
Write $\|w\|_{-1}^2=\langle w,G*w\rangle$ for the $H^{-1}(\R)$
norm squared. Spatial brackets on the line denote integration or
distributional pairing.

We record a weighted estimate which will also handle small currents.
Suppose
\begin{equation}\label{eq:controlled}
 v_s=\tfrac12(V(v))_{xx}-\partial_x J,\qquad
 w=\omega v\in L^2([0,1]\times\R),\qquad
 j=\omega J\in L^2([0,1];L^1(\R)).
\end{equation}
Here and below the equation includes its initial trace in distributions,
with $w(0)\in H^{-1}$. Set $z=\omega V(v)$,
$k=\omega'/\omega$ and $l=\omega''/\omega$. Then
\begin{equation}\label{eq:wflow}
 w_s=\tfrac12 z_{xx}-\partial_x(kz+j)+\tfrac12 lz+kj .
\end{equation}
For a difference of two solutions use the differences $w,z,j$
in the same equation. In either case $wz\ge m w^2$ and
$|z|\le M|w|$. With $E=\|w\|_{-1}^2$,
\begin{align}
 \tfrac12 E'(s)+c\|w\|_2^2
 &\le C E(s)+\int_{\R} |j| \big(|G'*w|+C|G*w|\big)\dd x .
 \label{eq:energyflow}
\end{align}
Indeed the second derivative gives
$\tfrac12\langle G*w-w,z\rangle$. The other terms in $z$ are bounded
by $C\sqrt E\,\|w\|_2$ since $\|G*w\|_{H^1}=\sqrt E$.
Both convolutions on the right are bounded in supremum norm by
$C\|w\|_2$. Thus
\begin{equation}\label{eq:flowbound}
 \sup_{s\le1} E(s)+\int_0^1\|w\|_2^2\dd s
 \le C\left(E(0)+\int_0^1\|j\|_1^2\dd s\right).
\end{equation}
For justification, convolve \eqref{eq:wflow} in space with a smooth
approximate identity and pair with the resolvent of the smoothed
field. The terms before imposing the inequalities converge in
$L^1$ in time. The difference of two smoothings has a right side in
the energy identity tending to zero in $L^1$, by the $L^2$ bounds
for $w,z$ and $L^2_s L^1_x$ bound for $j$. This gives convergence in
$C([0,1];H^{-1})$ and proves the identity including the traces.
In particular the unforced flow is unique in this weighted class.

For completeness, existence with $f\in L^2$ follows by implicit time
steps of size $h$. Given $v_{i-1}$ minimize over $q\in H^1(\R)$
\[
 \int_{\R} \left[\int_0^{q(x)}V^{-1}(r)\dd r
       +\tfrac h4 |q'(x)|^2-v_{i-1}(x)q(x)\right]\dd x .
\]
This is coercive and strictly convex. Its minimizer $q_i=V(v_i)$
satisfies $v_i-v_{i-1}=\tfrac h2 q_i''$.
Testing by $v_i$ gives
$\sup_i\|v_i\|_2^2+ c\sum_i h\|v_i'\|_2^2\le C\|f\|_2^2$.
Testing by $q_i-q_{i-1}$ for $i\ge2$ shows that $\|q_i'\|_2$ is
nonincreasing. Hence $\|v_i'\|_2\le C(ih)^{-1/2}\|f\|_2$.
The linear interpolants have bounded time derivative in
$L^2_s H^{-1}_x$ and are within $O(h)$ of the step functions in
$L^2_s H^{-1}_x$. This gives local $L^2$ compactness of the step
functions. Indeed spatial mollification at radius $r$ costs $O(r)$
in $L^2$ by the gradient estimate, and the mollified interpolants
are compact on bounded cylinders by their spatial and temporal
derivative bounds. Sending $h\to0$ then $r\to0$ passes the Lipschitz
flux to the limit and yields \eqref{eq:flow}, with $v(0)=f$.
The $L^2$ and positive-time gradient bounds hold at every $s>0$
by weak lower semicontinuity and distributional continuity.
In particular $v(s,\cdot)$ is continuous and
$\|v(1,\cdot)\|_\infty\le C\|f\|_2$.

This shows $I>0$. To see finiteness start with a smooth compactly
supported $f$ exceeding one on an interval. A positive test on that
interval still has positive pairing with $u^f$ at small time $s>0$.
Scaling $f$ to $f(\sqrt{s}\,\cdot)$ takes that time to one.
By \eqref{eq:flowbound} any positive pairing at time one persists
under small $L^2$ perturbations, so smooth compactly supported functions
suffice for the infimum. If $a=b$, the condition in \eqref{eq:action}
is $\sup_x(g_a*f)(x)>1$, where $g_a$ is the centered Gaussian
density of variance $a$. Therefore
$I(a,a)=1/(2\|g_a\|_2^2)=\sqrt{\pi a}$ by Cauchy--Schwarz and
scalar multiples of $g_a$.

\section{Macroscopic limits on exponentially rare events}\label{sec:rare}

We give a compactness statement for events of cost $O(N)$ in one
dimension, with space divided by $N$, time by $N^2$ and each
particle assigned mass $1/N$. The scale $N\to\infty$ may be real.
We write $A^N_s,B^N_s$ for the resulting empirical measures and
$\mu^N$ for the measure putting mass $1/N$ at each scaled reaction
time and site up to time one, including initial cancellations.
A law of large numbers alone would give no information on the events
needed for \eqref{eq:exact}.

\begin{proposition}\label{prop:rare}
Fix a homogeneous law as in Section~\ref{sec:rates}, and let $E_N$
be events along a sequence $N\to\infty$ with
$\limsup N^{-1}\log(1/\PP(E_N))\le \cB<\infty$.
There are a subsequence and outcomes in $E_N$ such that the following
conclusions hold.
\begin{enumerate}
\item The occupation measures $A^N_s\dd s,B^N_s\dd s$ converge
locally weakly to densities $A,B$, and $\mu^N$ converges locally
weakly to a nonnegative measure $\mu$ on $[0,1]\times\R$.
The signed measures converge at every time in spatial tests to a
distributionally continuous charge $u$ with $u=A-B$ almost
everywhere. We have $A B=0$ almost everywhere.
\item With $m_0=u(0)$ and
$\Lambda(q)=\log\EE\exp(q(\xi_0(0)+\delta))$, for all smooth
compactly supported $\varphi$,
\begin{equation}\label{eq:entropy0}
 \langle m_0+\delta,\varphi\rangle
 \le \cB+\int_{\R}\Lambda(\varphi(x))\dd x .
\end{equation}
\item For $(U,c)=(A,a),(B,b)$ there are currents $J_U$ satisfying
\begin{equation}\label{eq:loss}
 \partial_s U=\tfrac c2\partial_{xx}U-\partial_x J_U-\mu,
 \qquad
 \int_0^1\int_{\R}\frac{|J_U|^2}{2c U}\dd x\dd s\le \cB .
\end{equation}
The currents vanish where their densities vanish. The equations
include initial counts before cancellation and terminal survivors,
with nonnegative terminal traces. Moreover
\begin{equation}\label{eq:boundU}
 \|\omega U\|_{L^2(\dd s\dd x)}
 +\mathop{\rm ess\,sup}_{s\le1}\int_{\R}\omega^2 U(s,x)\dd x\le C
\end{equation}
uniformly for bounded $\cB$ and bounded initial means.
\end{enumerate}
For product initial laws with bounded continuous spatial profiles
sampled at $x/N$ and constant outside a compact interval, the
conclusions hold with the local mean and log moment in
\eqref{eq:entropy0}. In particular for $\cB=0$ the initial charge is
the prescribed mean and both currents vanish.
\end{proposition}

\begin{proof}
We give the extraction and the proof of segregation. All estimates
below are imposed on the same outcomes. If a countable family of
inequalities each fails with probability at most
$\exp(-(\cB+\epsilon)N)$ for some positive margin, we may enforce
each of them eventually by taking a diagonal subsequence. The margin
may depend on the inequality. Bounds with threshold $\cB$ are obtained
by imposing all positive rational margins.

\paragraph{Free paths.}
For each species continue its free walks after death. Interpolate
linearly between jump times, changing positions by at most $1/N$.
Mark each path by its scaled death time $\tau\in[0,1]$, or by the
isolated value $\infty$ for survival through time one.
Let $M^N$ be their marked empirical measure and $\nu^N$ its free-path
marginal. Write $P$ for Brownian path measure of variance parameter
$c$ started with the initial mean of that species times Lebesgue
measure, using the spatial profile in the inhomogeneous case.
The mean $P^N$ of $\nu^N$ converges on bounded starting intervals to
$P$ by the walk invariance principle and Riemann summation.
For a continuous path $X$ put $H(X)=\sup_{s\le1}\omega(X_s)$.
The finite measures $H P^N$ are uniformly tight and bounded.
Indeed the contribution from distant starts decays exponentially
by \eqref{eq:disp}, and on bounded starting intervals this follows
from the invariance principle.

For bounded measurable $F$ with $|F|\le C_F H$, independence gives
\begin{equation}\label{eq:pathmgf}
 \EE\exp(N\langle \nu^N,F\rangle)
 \le \exp\left(N\int(e^F-1)\dd P^N\right)
\end{equation}
by the Poisson formula or $1+x\le e^x$ for signs.
We can ensure uniform tightness of $H M^N$ on the selected outcomes.
For a compact set $K$ of free paths take $F=L H\ind_{K^c}$.
The right-hand exponent divided by $N$ is at most
$(e^L-1)\int_{K^c} H\dd P^N$. For tolerance $\epsilon$, choose
$L\epsilon>\cB+2$, then $K$ so the latter bound is less than one.
Use tolerances tending to zero, and a similar test for the total
mass. The mark space is compact. Take weak limits of $H M^N$ and
divide by $H$ to obtain $M$ with marginal $\nu$.
Equation~\eqref{eq:pathmgf} gives
\begin{equation}\label{eq:entpath}
 \int F\dd\nu\le \cB+\int(e^F-1)\dd P .
\end{equation}
For clarity, one may first use a countable determining family of
bounded continuous functions of finitely many rational-time values
with cutoffs in the starting position. On any bounded starting
interval these functions approximate bounded measurable tests in
$L^1(\nu+P)$ with a common supremum bound, by the monotone class
theorem and regularity. Then truncate in starting position, using
$\int H\dd(\nu+P)<\infty$. Thus \eqref{eq:entpath} holds for all
bounded tests dominated by a multiple of $H$, and in particular
$\nu\ll P$. The same exponential argument applied directly to the
initial signed count gives \eqref{eq:entropy0}.

The live occupation measures are read from $M$ by integrating up
to the mark. The death measures are read by evaluating at finite
marks. Both operations are continuous against compactly supported
tests after weighting by $H$, since evaluation errors are $O(1/N)$
in space. Each reaction gives the same location for both colours.
In signed tests at a fixed time $s$ we can include the stopped
positions $X_{s\wedge\tau}$ of all paths, since the stopped pair
contributions cancel up to the interpolation error. This proves
convergence and continuity of the charge even at atoms of the death
measure. At time one the isolated mark $\infty$ gives convergence of
the two terminal measures separately. At almost every intermediate
time each colour is given by paths with $\tau>s$.

\paragraph{Local square integrability.}
The weighted mass bound in \eqref{eq:boundU} follows from
\eqref{eq:entpath} with $F=H$. To obtain the other bound, take a
bounded compactly supported space-time test $g$ and put
$F(X)=\int_0^1 g(s,X_s)\dd s$. For a Brownian path started at any
space-time point, the expected remaining integral of $|g|$ is at
most $C\|g\|_2$, since the heat kernel is square integrable in
space-time on this time interval in dimension one. Also
$\int(\int_0^1 |g(s,X_s)|\dd s)^2\dd P\le C\|g\|_2^2$ by bounded
initial intensity and Cauchy--Schwarz. Order the times in the
exponential series. Integrating the last time conditionally gives a
factor at most $C\|g\|_2$ for each term beyond the second. Thus
$\int(e^F-1-F)\dd P\le C'\|g\|_2^2$ for $\|g\|_2$ sufficiently small.
Apply \eqref{eq:entpath} to $F$ and $-F$. By duality the free
space-time density under $\nu$ differs from the bounded one under
$P$ by an $L^2$ function of bounded norm. Live mass is dominated
by free mass, proving \eqref{eq:boundU}.

\paragraph{Segregation.}
Two opposite paths which are both alive through a positive time
cannot reverse their order before that time in the limiting support.
For instantaneous reaction this follows from the nearest-neighbour
property. For finite reaction, fix rational $0<r'<r<1$.
For any specified pair the probability that its free paths change
order by $r'$ and its pair clock does not ring during contact through
$r$ is at most $p_N=o(1)$, uniformly in the starting positions.
After first meeting, recurrence of the relative walk makes its local
time at zero over $(r-r')N^2$ tend to infinity in probability.
The strong Markov property gives the bound.

In a fixed bounded scaled starting interval there are at most $CN$
labels on the selected outcomes, for $C$ sufficiently large, by a
Poisson tail or \eqref{eq:pathmgf}. If two sets of at least
$\epsilon N$ labels of opposite colours each survive through $r$,
and every cross pair changes order by $r'$, pair subsets of
$\lfloor\epsilon N\rfloor$ labels by their initial indices.
Given initial labels, distinct specified pairs have independent
free paths and pair clocks. The probability of such sets, together
with the count bound, is at most
$2^{2CN}p_N^{\lfloor\epsilon N\rfloor}$.
This is smaller than any fixed exponential in $N$. Use the diagonal
selection for rational parameters and increasing starting intervals.
A strict reversal between two times before $r'$ persists on open
path neighborhoods, giving the asserted exclusion for the supports
of the limiting measures with $\tau>s$, for every $s>0$ by choosing
$r'<r<s$.

If their endpoint densities at time $s$ overlap on a set of positive
Lebesgue measure, disintegrate both live path measures at a common
endpoint in that set. Almost surely the paths drawn lie in the
respective supports. The conditional laws up to $s$ are absolutely
continuous with respect to Brownian paths run backwards from that
endpoint, by $\nu\ll P$ and reversibility under Lebesgue measure.
Two independent such reversed Brownian paths almost surely have
differences of both signs arbitrarily close to the common endpoint.
This contradicts the exclusion. Thus $A B=0$ almost everywhere.

\paragraph{The current bound.}
For a smooth compactly supported space-time function $\phi$, allowing
nonzero traces at both times, let $D_N(\phi)$ be the sum, over live
jumps of one colour, of the change of $\phi$ in space, minus its
predictable compensator, divided by $N$. Count a jump causing a
death before removing both labels. The exponential martingale for
jumps gives an upper bound of one for the expectation of
\[
 \exp\left\{N D_N(\phi)-
 \frac{cN^3}{2}\int_0^1\!
 \left\langle U^N_s,\sum_{\pm}
       \left(e^{\Delta_\pm\phi}-1-\Delta_\pm\phi\right)\right\rangle
 \dd s\right\},
\]
where $\Delta_\pm\phi=\phi(s,x\pm N^{-1})-\phi(s,x)$.
One can first use finite systems and then local convergence and
Fatou's lemma. Dividing the compensator in this exponent by $N$
gives the limit $\tfrac c2\iint U|\phi_x|^2$.
Summation along the paths gives, with counts before cancellation
at zero and live counts at time one,
\[
 D_N(\phi)\longrightarrow
 D(\phi)=\langle U_1,\phi_1\rangle-\langle U_{0-},\phi_0\rangle
 +\int\phi\dd\mu-\iint U(\phi_s+\tfrac c2\phi_{xx}) .
\]
The Taylor errors vanish by the local mass bounds.
Enforcing the exponential inequalities on a countable dense class
and passing to the limit yields
$D(\phi)\le \cB+\tfrac c2\iint U|\phi_x|^2$.
Optimization over scalar multiples and Hilbert space duality on
the closure of the gradients give $D(\phi)=\iint J_U\phi_x$
with the bound in \eqref{eq:loss}. This completes the proof.
\end{proof}

\section{The cost of a surviving minority particle}\label{sec:exact}

\subsection{Vanishing transport errors}

We now send the bias to zero after taking the macroscopic limit.
The next estimate distinguishes initial fluctuations from fluctuations
in the motions. The entropy bounds of Proposition~\ref{prop:rare}
apply separately to both. The mobility in the current bound is the
surviving density, which becomes small.

\begin{lemma}\label{lem:vanish}
Take any sequence of the limits of Proposition~\ref{prop:rare}
with the homogeneous initial laws of Theorem~\ref{th:small},
$\delta\downarrow0$ and $\cB\le K\delta^2$.
Along a subsequence there is $f\in L^2(\R)$ with
$\tfrac12\|f\|_2^2\le K\sigma^2$ such that
\begin{equation}\label{eq:strong}
 \omega(u/\delta-u^f)\longrightarrow0
 \quad\text{in }L^2([0,1]\times\R)
          \text{ and } C([0,1];H^{-1}(\R)).
\end{equation}
In addition $A/\delta$ and $B/\delta$ converge locally in
space-time $L^2$ to $(u^f)_+$ and $(u^f)_-$, and $J_U/\delta$
tends to zero locally in $L^1$.
\end{lemma}

\begin{proof}
Put $f_\delta=(m_0+\delta)/\delta$. Substitution of $\delta\varphi$
in \eqref{eq:entropy0} gives
\[
 \langle f_\delta,\varphi\rangle\le K+
     \int_{\R}\delta^{-2}\Lambda(\delta\varphi(x))\dd x .
\]
For $|\varphi|\le1$ supported on an interval of length two, the right
side is bounded uniformly. Thus the signed measures $f_\delta$
have uniformly bounded variation on each unit interval, independently
of its position. They have a locally weak limit $f$ along a subsequence,
and $\omega f_\delta\to\omega f$ strongly in $H^{-1}$ since the
weighted measures have tight total variation and the kernel $G$ is
bounded and continuous. For each fixed test, Taylor expansion gives
$\langle f,\varphi\rangle\le K+\tfrac12\sigma^2\|\varphi\|_2^2$.
By duality this is the claimed bound on $f$.

By segregation, $A=u_+$ and $B=u_-$. Subtracting
\eqref{eq:loss} gives \eqref{eq:controlled} for
\[
 v=1+u/\delta,\qquad J=(J_A-J_{B})/\delta.
\]
Use $w=\omega v$, $j=\omega J$ as before. For any measurable $g$,
Cauchy--Schwarz and \eqref{eq:loss} give
\begin{equation}\label{eq:current}
 \iint |j g|\le C_K\left(\iint \omega^2 |u|\,|g|^2\right)^{1/2}.
\end{equation}
The same bound holds for each $\omega J_U/\delta$.
Taking $g$ depending only on time, \eqref{eq:boundU} gives
$\|j\|_{L^2_s L^1_x}\le C_K$. Thus \eqref{eq:flowbound} gives
\[
 \sup_s\|w(s)\|_{-1}+\|w\|_{L^2(\dd s\dd x)}\le C .
\]
Since $|u|\le\delta(1+|w|/\omega)$, \eqref{eq:current} already
gives the asserted local $L^1$ convergence of the individual currents.

For strong convergence, use \eqref{eq:energyflow} for the difference
$W=\omega(v-1-u^f)$ from the unforced solution. For
$g=G*W$ or $G'*W$ we have $\|g(s)\|_2\le\|W(s)\|_{-1}$ and
$\|g(s)\|_\infty\le C\|W(s)\|_2$. Consequently
\[
 \iint \omega^2 |u||g|^2
 \le \delta\int_0^1\!\left(
 \|g\|_2^2+\|w\|_2\|g\|_2\|g\|_\infty\right)\dd s
 \le C\delta .
\]
The last inequality uses the uniform estimates for both solutions.
By \eqref{eq:current} the integral of the current error in the
difference inequality is $O(\sqrt\delta)$. The initial difference tends
to zero in $H^{-1}$, so Gronwall's inequality proves
\eqref{eq:strong}. Taking positive and negative parts proves the
remaining assertion.
\end{proof}

\subsection{A terminal condition forced by a single survivor}

The limiting empirical measure assigns zero mass to an individual
particle. We need a separate necessary condition for there to be even
one surviving $A$ at the origin.

\begin{lemma}\label{lem:lastwindow}
Fix a rational $s\in(0,1)$ and put $r=\sqrt{(1-s)/2}$.
For any $h>0$ the probability that
\begin{align*}
 &A_{N^2}(0)>0,\qquad B^N_s([-r,r])\ge h,\\
 &\mu^N([s,1]\times[-M r,M r])<c h
\end{align*}
is at most $C_{s,h}\exp(-c'\min(h,1)N r)$ for all large $N$.
Here $M,c,c'>0$ can be chosen independently of $s,h,N$ and of
the bias for bounded initial intensities.
\end{lemma}

\begin{proof}
Restart at $sN^2$. Set $l=rN$ so the remaining time is $2l^2$.
We test free $B$ paths starting at $|y|\le l$. During the first
$l^2$ units require them to stay in $[-Ml,Ml]$. At the intermediate
time, the probability of being at any prescribed site in either
$[\lceil l\rceil,2\lceil l\rceil]$ or its reflection, with this
restriction, is at least $c_1/l$. Indeed the unrestricted kernel
has this lower bound. Paths leaving the box in the first half of
the interval cost at most $C e^{-cM}/l$ by the maximal displacement
bound and the remaining heat kernel. Reverse the path to handle the
second half.

Consider any proposed tag starting anywhere at restart with path $Z$
ending at zero. For the second $l^2$ units use the first-contact test
of Lemma~\ref{lem:cross}, with its two starting intervals at the
intermediate time and with the larger box $[-Ml,Ml]$.
If the tag starts this second interval at a nonnegative site, take
the negative starting interval and require the free $B$ to end
strictly positive to force a crossing. Use the reflected condition
for a negative tag start. The proof of Lemma~\ref{lem:cross} applies
verbatim to the pending mass on each side. More precisely the
Poisson martingale bound holds for the unconditioned tag from
any starting point. On the event that it ends at zero the order
argument then gives at least $c_2 l$ total success mass, except on
an event of unconditional probability $O(e^{-c_3 l})$.
No conditioning of the target jump process on its endpoint is used.

By the first half of the test, for each such good tag the probability
of success from every $|y|\le l$ is at least $c_1 c_2$.
For a fixed candidate, given its path and the restart configuration,
the tests on the free $B$ paths are independent. Except with
probability at most $e^{-c_4 hN}$ they give at least $c_5 hN$ successes
when the count is at least $hN$. If the tag survives, each success
requires a distinct death in the box during the time window. Indeed,
as in Section~\ref{sec:line}, use independent tests for immediate
reaction or thin the actual pair clocks for finite reaction.
The successful free path stays in the box through its ring, so
survival of the tag requires that its partner has already died there.
This implication concerns actual deaths in the original system.

It remains to allow for all candidates. Within distance $N^3$ of the
origin the expected number at restart is $O(N^3)$ by free domination.
For more distant starts sum the free probabilities of reaching the
origin, using the Poisson tail for the number of jumps. The latter
sum is superexponentially small. A union bound proves the lemma after
reducing the constants.
\end{proof}

\subsection{The lower bound on the cost}

Suppose along a sequence $\delta\downarrow0$ the inner lower limit
in \eqref{eq:exact} is less than $K_0<K<I(a,b)/\sigma^2$.
For each bias take $t=N^2$ along a sequence witnessing this inequality.
We may use the events $E_N=\{A_{N^2}(0)>0\}$ in
Proposition~\ref{prop:rare} with $\cB=K\delta^2$. Indeed, by free
domination the contribution from $A_{N^2}(0)>N$ is smaller than
every exponential in $N$, and otherwise the density is at most
$N\PP(E_N)$ plus this tail.

In the diagonal selection impose the conclusions of
Lemma~\ref{lem:lastwindow} for all rational $s$ and all $h=\delta q$
with positive rational $q$ for which
$c'\min(\delta q,1)r>K\delta^2$. This is legitimate since the
exceptional events have strictly larger cost. For each fixed
$s,q$ the inequality holds for all sufficiently small $\delta$.

Apply Lemma~\ref{lem:vanish}. The limiting profile has
$\tfrac12\|f\|_2^2\le K\sigma^2<I(a,b)$.
It follows that $u^f$ is nonpositive everywhere on an entire final
time interval. Indeed a positive value at time $s$ would give the
admissible input $f(\sqrt s\,\cdot)$ in \eqref{eq:action} of cost
$\|f\|_2^2/(2\sqrt s)$, which is too small for $s$ sufficiently
close to one. On this interval the equation reduces to the linear
heat equation of speed $b$. Its solution is strictly negative at
every point after the left endpoint since $u^f+1\in L^2(\R)$
at positive times and the heat kernel is strictly positive.

Fix a rational $s$ strictly inside this interval and a smooth
$0\le\zeta\le1$ supported in $(-r,r)$ with
$\langle -u^f(s),\zeta\rangle>2q$ for some positive rational $q$.
By \eqref{eq:strong} and the signed convergence at time $s$,
$B^N_s([-r,r])\ge\delta q$ for small $\delta$ and then sufficiently
large $N$ along the chosen sequences. Hence
\[
 \mu([s,1]\times[-Mr,Mr])\ge c\delta q
\]
by the closed-set bound for weak convergence. On the other hand
choose a nonnegative space-time cutoff $\phi$ equal to one on that
cylinder, compactly supported in space and vanishing up to some
earlier time within the nonpositive interval. The equation for $A$
and nonnegative terminal trace give
\[
 \int\phi\dd\mu\le
 \iint A(\phi_s+\tfrac a2\phi_{xx})+\iint J_A\phi_x=o(\delta).
\]
Here Lemma~\ref{lem:vanish} gives $(u^f)_+=0$ on the support in the
limit. The contradiction proves the lower bound on the cost.

\subsection{Attainment by a change of initial law}

Take any smooth compactly supported $f$ admissible in
\eqref{eq:action}. At site $x$ shift the sign probability by
$\delta f(x/N)/2$. For Poisson counts use the two new means
\[
 \alpha+\frac{\delta\alpha}{\alpha+\beta}f(x/N),
 \qquad
 \beta-\frac{\delta\beta}{\alpha+\beta}f(x/N).
\]
These are valid laws for all sufficiently small $\delta$. In both
cases the new mean charge is $\delta(f-1)$ in scaled coordinates.

For fixed such $\delta$ the terminal signed field under this product
law converges in probability in spatial tests to $\delta u^f(1)$.
Indeed if convergence of a test failed on a subsequence of positive
probability, Proposition~\ref{prop:rare} with cost zero would give
a limit with prescribed initial charge and zero currents. By
segregation its charge satisfies \eqref{eq:flow}, scaled by $\delta$,
since $\Psi$ is positively homogeneous. The uniqueness in
\eqref{eq:flowbound} contradicts failure of convergence.
A positive test supported on a region where $u^f(1)>0$ therefore
detects order $N$ surviving $A$ particles with probability tending to
one at fixed bias.

The log likelihood ratio of the tilted law to the original, divided
by $N$, converges in tilted probability to the integral of the
one-site relative entropy by independence and bounded second moments
on the compact region of change. Taylor expansion of the Bernoulli
or Poisson entropy gives for that integral
\[
 \frac{\delta^2}{2\sigma_\delta^2}\int_{\R} f^2\dd x+O_f(\delta^3).
\]
Restricting to the event of typical likelihood and positive terminal
test gives the same upper bound on
$\limsup_{N\to\infty} -N^{-1}\log\rho(N^2)$, since the original
expected count in any fixed scaled interval is $O(N)\rho(N^2)$.
Divide by $\delta^2$, send $\delta\downarrow0$ and take the infimum
over $f$. This proves Theorem~\ref{th:small}.

\section{From one survivor to a positive density}\label{sec:amplify}

In this section the reaction is instantaneous and the dimension is
one. We show how to turn the survival of one particle into that of
a small positive fraction of the particles in a diffusive interval,
at arbitrarily small additional cost. This step is essential. Even
a full large deviation principle for the empirical charge would
assign zero mass to the single particle in the original event.

Write $A^N_s,B^N_s$ for the scaled measures of
Section~\ref{sec:rare}. Let $\cD_+$ be the set of smooth, compactly
supported nonnegative functions on the line.

\begin{proposition}\label{prop:amplify}
Suppose $\kappa=\infty$ and, along a sequence $N\to\infty$,
\[
 \limsup -N^{-1}\log\PP(A_{N^2}(0)>0)\le L<\infty .
\]
For each $\eta>0$ there are a subsequence, $\zeta\in\cD_+$ and
$\theta>0$ such that
\[
 \limsup -N^{-1}\log\PP(\langle A^N_1-B^N_1,\zeta\rangle>\theta)
 \le L+\eta .
\]
\end{proposition}

We first construct a tube through which many $A$ particles can be
sent after a small number of changes to the initial data. A feature
of the construction is the choice of the starting time. Along the
trajectory of a surviving particle one may encounter many $B$
particles just as they die. We can use an $A$ about to cause one
of the last such deaths to begin the passage.

\subsection{The limiting trajectory and its contacts}

Apply Proposition~\ref{prop:rare} to the events in the hypothesis.
We may additionally require that every neighborhood of the limiting
pair of marked measures $H M_A,H M_B$ has probability of cost at
most $L$ along the selected subsequence, even in intersection with
the original events. Indeed, use a countable base for weak convergence
of the two finite measures. For each basic set and positive rational
$\epsilon$, exclude its intersection with the event whenever this
has probability below $\exp(-(L+\epsilon)N)$. Each exclusion is
admissible in the diagonal selection, and every open neighborhood
of the limit eventually contains the selected pair. Here cost
means the upper limit of the negative logarithm divided by $N$.

There are no atoms of the time marginal of the death measure at any
$s>0$, locally in space. Otherwise the paths with $\tau=s$ of the
two colours have a common nonzero endpoint measure. Their paths
are ordered up to $s$ by the argument for segregation in
Proposition~\ref{prop:rare}, applied at times strictly before $s$.
The same reversed Brownian path argument at $s$ gives a contradiction.
In particular, the live measures at every positive time are
determined continuously at the limit by the marked measures.
The initial measures before cancellation are read directly from the
starting positions.

For the selected outcomes take a surviving $A$ ending at zero.
Its entire scaled path stays in a fixed bounded interval along a
subsequence. To see this, \eqref{eq:entpath} bounds the free and
live mass in every unit spatial interval at every time by a common
constant, by testing membership in that interval. For a fixed
smooth nonnegative nonzero $\varphi$ supported in $(1,2)$ write
$\varphi_R(x)=\varphi(x/R)$. By \eqref{eq:entropy0} with
$R^{-1/2}\varphi_R$ and by \eqref{eq:loss},
\[
 \langle u(1),\varphi_R\rangle
 \le -\delta R\int\varphi\dd x+O(\sqrt R)+O(R^{-1})+O(R^{-1/2}).
\]
The last two errors come from diffusion and the currents. The same
holds on the left. Thus there are terminal $B$ particles on both
sides in the limit. By convergence of the marked measures we can
choose one on each side in the selected outcomes with uniformly
bounded paths. The $A$ cannot pass either of them.

Take a Hausdorff limit $K$ of the graphs of the interpolated
surviving paths in $[0,1]\times\R$. Its sections $K_s$ are nonempty
compact intervals, by the intermediate value theorem on intervals
shrinking to $s$. Write $m=\min(\tau,1)$. Almost every limiting
$B$ path lies on one side of the whole graph up to its death, in
the sense that either
\[
 X_s\le\min K_s\quad (0\le s<m),\qquad\text{or}\qquad
 X_s\ge\max K_s\quad (0\le s<m).
\]
Indeed approximate a point in the support by empirical marked
paths, keep a subsequence with the same order relative to the tag,
and use graph convergence at each $s<m$. Interpolation changes the
order inequalities by at most $2/N$.

Almost surely for $M_B$ these inequalities are strict throughout
$[0,m)$. For instance a contact from below would force
$\sup\{X_s-x:(s,x)\in K,\ 0\le s\le r\}=0$ for some rational
$r<m$. Under Brownian path measure with Lebesgue starting position
this supremum has no atoms, by translation of the starting point.
Use \eqref{eq:entpath}. For survivors the same argument includes
$r=1$. Hence contacts with $K$ up to and including the end of a
live path can occur only at deaths, apart from a null set.

\subsection{A tube with few potential visitors}

For a prescribed $\lambda>0$ we now find a deterministic starting
time $s\in[0,1)$, a continuous polygonal curve $z$ on $[s,1]$,
a radius $r>0$ and a time tolerance $h>0$ with the following
properties. The curve stays in a fixed bounded interval independent
of $\lambda$. On an event of cost at most $L$ along the subsequence,
all sufficiently large systems have the following features.
\begin{enumerate}
\item If $s>0$, there are at least $cN$ live $A$ particles within
$r/4$ of $z(s)$ at $s$, for some $c>0$.
\item Fewer than $\lambda N$ free $B$ paths have
\begin{equation}\label{eq:tubevisit}
 |X_t-z(t)|\le 2r
 \quad\text{for some }t\in[s,1]\text{ with }t\le m+h .
\end{equation}
Here $m$ uses the death times in the unmodified system.
\end{enumerate}
The allowance $h$ will account for the possible extension of many
different lifetimes when some $A$ particles are set aside.

To prove these assertions, first suppose the restriction of $\mu$
to $K$ at positive times has positive mass, and let $S$ be the
supremum of the time support of this restriction. Take $s_0>0$
below and sufficiently close to $S$. The $M_B$ mass of paths
meeting $K$ in $[s_0,1]$ at or before $m$ is less than $\lambda/4$,
by the absence of positive-time atoms and the contact property.
Consequently for some $d>0$ and $h>0$ the mass is less than
$\lambda/2$ even for distance at most $d$ in space-time from
$K$ and $t\le m+h$, with $t\in[s_0,1]$. This follows by continuity
from above for closed events involving paths visiting a fixed
compact interval. Such paths have finite mass since $H$ is bounded
below there.

There is a death point $(t_*,x_*)\in K$ in the support of this
restriction with $s_0<t_*<1$. Hence at some deterministic
$s\in(s_0,t_*)$ arbitrarily near $t_*$ there is positive live $A$
mass arbitrarily near $x_*$. For example take a support path of
$M_A$ ending in a death near the given point and use continuity
just before its mark. Choose $0<r<d/10$, take this live mass in
$(x_*-r/4,x_*+r/4)$ and start $z$ at $x_*$. Keep it constant up
to $t_*$ and then join successive points of $K$ on a sufficiently
fine partition starting at $(t_*,x_*)$. All these segments are
within $d/2$ of $K$. Indeed, any contrary sequence would have
two limiting endpoints in one section of $K$, which contains the
entire interval between them. These choices give the two properties
at the limit with strict margins.

If the restriction has zero mass, take $s=0$. Choose $s_0>0$
small. On $[s_0,1]$ the construction works starting at any
$z(s_0)\in K_{s_0}$, with no need for a supply of $A$ particles.
On $[0,s_0]$ use the constant $z(s_0)$. By first taking $s_0$
small and then $r$ small we can make the mass of all free $B$
paths entering this initial tube less than $\lambda/4$. Indeed,
the starting measure is absolutely continuous on a compact interval
and the free paths are continuous. The estimate is uniform in the
bounded choice of the centre, by subsequence compactness. This
argument allows an atom of the death measure at zero.

Finally \eqref{eq:tubevisit} is closed in the path and mark.
Its indicator divided by $H$ is bounded and upper semicontinuous.
For the supply of $A$ particles we use an open spatial interval
and $\tau>s$. Thus both properties hold throughout a neighborhood
of the limiting marked measures, with $c>0$ chosen sufficiently
small. The cost assertion follows from the initial selection.

\subsection{Setting particles aside and deleting initial labels}

Fix the tube and let $k=\lfloor\epsilon N\rfloor$, with
$\epsilon>0$ sufficiently small. If $s>0$, select $k$ of the
specified $A$ particles by a rule using only the history through
$s$. Remove them at $s$ and run the remaining system on the same
free paths. We call this the background. If $s=0$, in the Poisson
case keep the original system as background. In the sign case empty
$k$ predetermined sites within $r/4$ of $z(0)$, before any motion.
There are enough sites for small $\epsilon$.

The number of background $B$ labels visiting the closed tube of
radius $r$ during $[s,1]$ while alive, including at death, is at most
\begin{equation}\label{eq:visbound}
 \lambda N+k/h .
\end{equation}
Indeed, first consider only the removals of $A$ particles. For each
original $B$ the new capped lifetime $m'$ satisfies $m'\ge m$, by
the one-particle coupling. At any time there are at most $k$ extra
live $B$ labels. Integrating this assertion in time gives
\[
 \sum_{B}(m'-m)\le k .
\]
There are at most $k/h$ extensions longer than $h$. Each other
visitor satisfies \eqref{eq:tubevisit}, allowing the interpolation
error. Further removal of initial $B$ labels in the sign case only
shortens the remaining lifetimes. This proves \eqref{eq:visbound}
even if the identity of the extra live particles changes many times.

Take $\epsilon<\lambda h$. Delete all at most $2\lambda N$
visiting $B$ labels from the original initial data, in addition to
the specified empty sites when applicable. For the sign law replace
each such $B$ by an $A$. For $s>0$ the selected labels still survive
to $s$ with their original paths. On setting them aside there, the
remaining system has a subset of the former live $B$ labels at
all later times. This follows by the same inclusion coupling,
removing the same $k$ labels from both systems at $s$. No live $B$
in this modified background enters the closed tube.

Restore the selected $A$ particles at $s$ with new independent
future walks. For $s=0$ place $k$ new $A$ particles on the emptied
sites for signs, or add $k$ independent $A$ particles with uniform
starting sites within $r/4$ of $z(0)$ for Poisson counts. In every
case use fresh independent walks from the indicated positions.
The probability that all $k$ stay strictly within $r/2$ of the
curve until time one is at least $p_*^k$, for a constant $p_*>0$
depending on the tube. This follows from the invariance principle
and positive Brownian probability of a uniform neighborhood of a
polygonal path, uniformly over the compact interval of starting
offsets. On this event all these particles survive and the background
is unchanged. Taking $\zeta\in\cD_+$ equal to one within $r/2$ of
$z(1)$ and zero outside radius $r$ gives
$\langle A^N_1-B^N_1,\zeta\rangle\ge k/N$.

\subsection{Probability of the modified data}

We detail the comparison because the deleted labels were identified
using the future of the walks. Put independent continuous priorities
on the labels so that deletions keep the relative order of the
others. Write $F_N$ for the desired terminal event with
$\theta=\epsilon/2$. A free $B$ visiting the tube must enter
$[-R,R]$ in scaled coordinates by time one, with $R$ fixed
independently of $\lambda$. The sum $D_N$ of the probabilities
of this latter visit over starting sites, for one free $B$ per
site, satisfies $D_N\le C_R N$ by \eqref{eq:disp}.

In the case $s>0$ the set to delete is determined without the
post-$s$ increments of the selected labels. Conditional on their
pasts and all other free walks these increments are independent
and fresh. On histories with insufficient supply use the identity
map. Resampling therefore preserves the full law since the choice
uses only the past and preserves the conditional product law of
the future walks. The initial event may constrain the increments. We
discard that constraint by projecting onto the other data, keeping
the supply of labels and the bound on the number of background
visitors. This gives an event of at least the original probability.
For $s=0$ the new walks are simply independent. In the Poisson case
at $s=0$ additionally require that the original $A$ count in
$[-R,R]$ be at most $C N$, with $C$ large enough that the discarded
event has cost above $L+1$.

Let $P_N$ denote the probability of the resulting event before
resampling. In the Poisson case,
\begin{equation}\label{eq:mecke}
 p_*^k P_N\le
 \sum_{j\le 2\lambda N}\frac{(\beta D_N)^j}{j!}\,
 C_r^k\,\PP(F_N)
\end{equation}
for some finite $C_r\ge1$. In fact, sum over all unordered sets of
$j$ initial $B$ labels with free visits to $[-R,R]$. For each set
keep only the visit requirements on the deleted walks and the
event $F_N$ on the remaining configuration. The Poisson insertion
formula gives the displayed factor, since integrating out the
deleted walks leaves the original Poisson law. Equivalently at
each site use $\binom{n}{i}\beta^n/n!=
(\beta^i/i!)\beta^{n-i}/(n-i)!$ and independence of the marks.
For $s>0$ the resampled walks before deletion have their original
law and we can use $C_r=1$. For $s=0$ the extra $k$ uniform $A$
labels give likelihood ratio
$(n)_k/(\alpha l_N)^k$ with respect to the original law,
where $n$ is the new count on the $l_N$ possible starting sites
and $(n)_k$ is the falling factorial. We retain $n\le CN+k$,
so $l_N\ge c_r N$ gives the claimed factor.

For signs, the analogous upper bound on $p_*^k P_N$ is
\[
 p^{-k}\sum_{j\le 2\lambda N}\frac{((1-p)D_N/p)^j}{j!}\,
 \PP(F_N).
\]
Indeed for a specified set of sites to flip, integrate out the old
$B$ paths with their visit requirements and insert fresh $A$ paths
at these sites. Relative to the original law the factors are at
most $(1-p)/p$ times the individual free visit probabilities.
The predetermined reset sites, disjoint from the flips, cost at
most $p^{-k}$, and only occur when $s=0$. Summation over distinct
sites gives the factorial bound. In both comparisons one may first
sum over bounded starting regions and then increase the regions.
All event implications use fixed labels even if a different choice
would have been made after modification.

The logarithm of each sum of visit factors is at most
$C_R'\lambda\log(1/\lambda) N+o(N)$ for small $\lambda$.
Choose $\lambda$ first and then $\epsilon$ small for the resulting
tube, so that this cost and the logarithms of all factors raised
to $k$ together are below $\eta N$ for large $N$. This proves
Proposition~\ref{prop:amplify}.

\section{A path large deviation principle for the charge}\label{sec:ldp}

We continue in one dimension, now allowing all the reaction rates
of Section~\ref{sec:rates}. This section gives the action and a
matching upper bound on probabilities. We prove attainability in
Section~\ref{sec:control}. The distinction between a terminal
positive charge and a single survivor in
Proposition~\ref{prop:amplify} will then give the survival exponent.

Hydrodynamic limits for related exclusion systems already lead to
a two-phase Stefan equation. Sasada~\cite[Theorem 2.2]{Sasada}
treats a gradient model on a torus with annihilation and no creation.
De Masi, Funaki, Presutti and Vares~\cite[Theorem 1.1]{DFPV} obtain
segregation and a two-phase limit for a growing killing rate.
Here particles of the same species move independently and may
share a site. We need the cost of atypical evolutions on the
whole line, including the flux at vanishing density.

Write
\[
 \ell(y)=\sup_{q\in\R}\{qy-\log\EE e^{q\xi_0(0)}\}.
\]
In this formula the moment generating function is
$\exp(\alpha(e^q-1)+\beta(e^{-q}-1))$ for Poisson counts
and $pe^q+(1-p)e^{-q}$ for signs.
Use the space $\cX$ of distribution-valued paths for which
$\omega u\in C([0,1],H^{-1}(\R))$, with the norm of this last
space. We use the following class of evolutions.

\begin{enumerate}
\item At each time $u$ has a density with positive and negative
parts $A,B$ continuous in time in local weak measure topology.
For $U=A,B$ we require
\[
 \sup_{0\le s\le1,\ x\in\R}\int_x^{x+1}U(s,y)\dd y<\infty,
 \qquad \omega U\in L^2([0,1]\times\R).
\]
\item There are a common finite nonnegative measure $\mu$ on
$(0,1]\times\R$ and currents $J_U$ such that
\begin{equation}\label{eq:euler}
 \partial_s U=\tfrac c2\partial_{xx}U-\partial_x J_U-\mu,
 \qquad (U,c)=(A,a),(B,b).
\end{equation}
These equations include the two time traces in the weak formulation.
At zero the initial data are $(u(0))_\pm$, after macroscopic
cancellation. Thus $\mu$ here omits the mass at time zero in
Proposition~\ref{prop:rare}.
\end{enumerate}
Define
\begin{equation}\label{eq:dynact}
 \cI(u)=\inf\left\{\int_{\R}\ell(u(0,x))\dd x+
 \sum_{(U,c)}\int_0^1\!\int_{\R}\frac{J_U^2}{2cU}\dd x\dd s\right\}
\end{equation}
over these representations of $u$, with empty infimum $+\infty$.
A quotient at zero is zero for zero numerator and infinite otherwise.
In particular the charge satisfies
\[
 \partial_s u=\tfrac12\partial_{xx}\Psi(u)-\partial_x J,
 \qquad J=J_A-J_B .
\]
Since the phases are disjoint the sum of the two integrands in
\eqref{eq:dynact} is $J^2/(2|\Psi(u)|)$. Keeping the individual
equations specifies the admissibility condition at the interface.

For the continuous interpolation $Y^N$ of the scaled charge, use
the signed sum of the masses at the interpolated stopped positions
$X_{s\wedge\tau}$ from Section~\ref{sec:rare}, with mass $1/N$ per
particle. The actual empirical charge is the same signed sum at the
unmodified stopped positions, since the positions of a cancelled
pair coincide.

\begin{theorem}\label{th:ldp}
For both initial laws, any $a,b>0$ and $0<\kappa\le\infty$, the
paths $Y^N$ satisfy a large deviation principle of speed $N$ on
$\cX$ with good rate function $\cI$. In particular for closed
$F\subset\cX$ and open $O\subset\cX$,
\begin{align*}
 \limsup_{N\to\infty}N^{-1}\log\PP(Y^N\in F)&\le-\inf_F\cI,\\
 \liminf_{N\to\infty}N^{-1}\log\PP(Y^N\in O)&\ge-\inf_O\cI .
\end{align*}
\end{theorem}

\begin{proof}[Proof of the upper bound]
We strengthen the extraction in Proposition~\ref{prop:rare}.
First, the signed paths there converge in $\cX$. Indeed
\[
 (X,\tau)\longmapsto
 \left(\frac{\omega(X_{s\wedge\tau})}{H(X)}
                      \delta_{X_{s\wedge\tau}}\right)_{0\le s\le1}
\]
is bounded and continuous into $C([0,1],H^{-1})$. Here $\delta_x$
denotes a point mass. By the kernel $G$, the $H^{-1}$ distance
between two point masses is at most the square root of their
separation. Integrals of the displayed map converge in norm by
tightness and uniform approximation on compact sets by continuous
maps with finite-dimensional range. This also proves that the
interpolation error in the weighted uniform norm is bounded by
$C N^{-1/2}\sum_U\int H\dd M_U^N$. By \eqref{eq:pathmgf} the
probability of error greater than any fixed positive number decays
faster than every exponential in $N$.

At every $s>0$ the paths with $\tau=s$ have zero mass by the
no-atom argument of Section~\ref{sec:amplify}. That argument uses
only the absence of order reversals in the limit, which holds also
at finite reaction rates. Thus the live measures have weakly
continuous traces on $(0,1]$, with disjoint densities at each
positive time. The right limits at zero are obtained from the
paths with $\tau>0$. Their starting densities are disjoint as well.
If they overlapped, the argument with two paths conditional on the
same position would apply forwards from time zero, using absolute
continuity with respect to Brownian motion. The densities therefore
equal the two parts of $u(0)$. The bounds on unit intervals follow
as in Section~\ref{sec:amplify}.

Next the initial entropy and both current costs may be charged to
the same budget. Multiply the initial exponential test by the
joint jump exponential in Proposition~\ref{prop:rare}, with separate
test functions for the two species. The jump factors have conditional
expectation at most one in product since the jumps are disjoint,
counting a jump causing a death only for the jumping species.
For every initial test $q$ and two space-time tests $\phi_U$ we obtain
\begin{align*}
 &\langle u(0),q\rangle-\int_{\R}\log\EE e^{q(x)\xi_0(0)}\dd x\\
 &\qquad{}+\sum_{(U,c)}
 \left(D_U(\phi_U)-\tfrac c2\iint U|(\phi_U)_x|^2\right)\le\cB .
\end{align*}
Here $D_U$ is the limiting compensated jump functional from that
proof. Taking independent suprema gives a representation of cost
at most $\cB$. For the currents use the Riesz representatives
in the respective closures of gradients. For the initial term
first maximize over finitely many rational values, including zero,
on a bounded interval. The resulting bounded measurable tests are
approximated there by smooth tests with the same uniform bound,
then monotone convergence gives the integral of $\ell$.

Finally, $\int (u(0))_+\dd x<\infty$, since for some small $q>0$
the initial log moment is negative and $\ell(y)\ge qy$ for $y\ge0$.
Integrate the $A$ equation after time zero against a nonnegative
cutoff equal to one on $[-R,R]$ and zero outside $[-2R,2R]$.
The diffusion and current errors are $O(R^{-1})$ and $O(R^{-1/2})$
by the unit mass and action bounds. Thus the positive-time death
measure is finite. The class in \eqref{eq:euler} now contains the
limit with cost at most $\cB$. Applied to events $Y^N\in F$ along
a subsequence witnessing the upper limit, this proves the closed-set
bound.
\end{proof}

\section{Attainment of the charge action}\label{sec:control}

A drift that is square integrable against a target density may be
very large where the target is small. Applying it to every particle
of an approximating system could have arbitrarily high cost. Our
rule applies the drift only up to the prescribed mass, averaged
over each of a finite collection of cells. We first identify the
equation obtained when the cells shrink.

\subsection{Uniqueness under a mass constraint}

Fix a representation of a path $u$ of finite cost in
\eqref{eq:dynact}. Put $U_+=A$, $U_-=B$ and
$h_\pm=J_{U_\pm}/U_\pm$, set equal to zero where the denominator
vanishes. Define the currents for a second charge $v$ by
\begin{equation}\label{eq:capflow}
 F_\pm(v)=h_\pm\min(U_\pm,v_\pm).
\end{equation}
In particular the action of these currents against the two phases
of $v$ is at most the current action for $u$.

\begin{proposition}\label{prop:match}
Let $v$ have the same initial charge and satisfy the conditions of
\eqref{eq:euler} with its own common loss measure and with currents
\eqref{eq:capflow} for its positive and negative parts. Then $v=u$.
\end{proposition}

\begin{proof}
Write $D=v-u$ and $W=|v|+|u|$. The same coefficient
$\gamma\in[m,M]$ works in the two identities
\[
 \gamma D=\Psi(v)-\Psi(u),\qquad
 \gamma W=|\Psi(v)|+|\Psi(u)|.
\]
For equal signs use the common slope and for opposite signs use
the weighted average of the two slopes with weights $|v|,|u|$.
Write the difference of the signed currents as $hD$, taking $h=0$
on $\{D=0\}$. Then
\begin{equation}\label{eq:shared}
 \partial_s D=\tfrac12(\gamma D)_{xx}-\partial_x(hD),\qquad
 \partial_s W=\tfrac12(\gamma W)_{xx}-\partial_x J_W-\nu ,
\end{equation}
where $\nu$ is twice the sum of the two loss measures. Moreover
\[
 \iint h^2 W<\infty,\qquad
 \iint |J_W|^2/W<\infty .
\]
The latter bound follows by Cauchy--Schwarz for the sum of the
four currents. For the former, where the signs agree and $|v|\ge
|u|$ the current difference vanishes. Where the signs agree and
$|v|<|u|$, the drift $h$ equals the corresponding target drift
and $W\le2|u|$. At opposite signs $|D|=W$ and only the target
current contributes. These statements also give the bound at
zero by the same formulas.

Fix $T\in(0,1]$ and a smooth compactly supported terminal test $g$.
Choose smooth compactly supported $h_n$ converging to $h$ in
$L^2(W\dd x\dd s)$. Choose smooth $\gamma_n\in[m,M]$, constant
outside compact sets, and solve backwards on $[0,T]$
\[
 \phi_s+\tfrac12\gamma_n\phi_{xx}+h_n\phi_x=0,\qquad
 \phi(T)=g .
\]
The maximum principle gives $\|\phi\|_\infty\le\|g\|_\infty$.
For fixed $h_n$ we have
\begin{equation}\label{eq:adjoint}
 \|\omega^{-1}\phi_{xx}\|_{L^2([0,T]\times\R)}\le C_n
\end{equation}
independently of the derivatives of $\gamma_n$. Indeed in forward
time the equation for $f=\omega^{-1}\phi$ has the same principal
coefficient and bounded lower order coefficients controlled by
$m,M,\|h_n\|_\infty$. Pair it with $f-f_{xx}$. The leading negative
term is at most $-m\|f_{xx}\|_2^2/2$ and the other terms cost at
most $m\|f_{xx}\|_2^2/4+C_n'\|f\|_{H^1}^2$. Gronwall's inequality
gives \eqref{eq:adjoint} together with a uniform-in-time $H^1$
bound on $f$. For clarity, the classical smooth solution may be
obtained by the diffusion with coefficients $\sqrt{\gamma_n},h_n$.
For each fixed smooth pair, the bounded diffusion and drift give
Gaussian tails for travel from a distant point to the support of
$g$. The first two spatial derivatives of the diffusion flow have
bounded moments on the time interval by differentiating the
stochastic equation and applying Gronwall's inequality. Thus the
solution and its first two spatial derivatives decrease faster
than exponentially. This justifies the integrations on the line
and the use of $\phi,\phi^2$ in \eqref{eq:shared} by cutoffs.

After fixing $h_n$, take $\gamma_n$ close enough to $\gamma$ in
$L^2(\omega^2 W^2\dd x\dd s)$ that
$\iint W|\gamma-\gamma_n||\phi_{xx}|\le1/n$,
by \eqref{eq:adjoint}. Testing the second equation in
\eqref{eq:shared} with $\phi^2$ now gives, for
$Q=\iint_{[0,T]\times\R} W|\phi_x|^2$,
\[
 m Q\le \langle W(T),g^2\rangle+
 \|g\|_\infty^2\nu((0,T]\times\R)+\|g\|_\infty/n+
 2\|g\|_\infty\left(\iint |J_W-h_n W|^2/W\right)^{1/2}\sqrt Q .
\]
Thus $Q$ is bounded independently of $n$. Testing the first equation
with $\phi$ and using $D(0)=0$ yields
\[
 |\langle D(T),g\rangle|
 \le 1/(2n)+\|h-h_n\|_{L^2(W\dd x\dd s)}\sqrt Q\longrightarrow0.
\]
This proves the proposition.
\end{proof}

\subsection{A change of rates in spatial cells}

Fix a representation of $u$ with total cost $I<\infty$. For an
integer $j$ partition $[-j,j)$ into half-open intervals $C$ of
length $1/j$ and $[0,1]$ into time intervals of length $1/j$.
Write $U_{\pm,j},J_{\pm,j}$ for the averages of $U_\pm,J_{U_\pm}$
on the space-time rectangles, extended by zero outside. Put
$h_{\pm,j}=J_{\pm,j}/U_{\pm,j}$ with the zero convention. For
fixed $j$ these functions are bounded. For the initial law use
the spatial averages $m_j$ of $u(0)$ on the cells, extended by
$-\delta$ outside. Jensen's inequality gives
\begin{equation}\label{eq:cellcost}
 \int\ell(m_j)\dd x+
 \sum_{(\pm,c)=(+,a),(-,b)}
 \iint \frac{h_{\pm,j}^2 U_{\pm,j}}{2c}\le I .
\end{equation}

At each site use the exponential tilt of the initial charge with
mean $m_j(x/N)$. This has relative entropy $\ell(m_j(x/N))$.
For Poisson counts the new means are $\alpha e^q,\beta e^{-q}$,
where their difference is the desired charge. For signs use
probability $(1+m_j(x/N))/2$, including either deterministic endpoint.

For each species and cell let $d^N(s,C)$ be the scaled mass of
that species in $C$ just before $s$, divided by $|C|$. Set
\[
 H^N_\pm(s,C)=h_{\pm,j}(s,C)
    \min\{1,U_{\pm,j}(s,C)/d^N(s,C)\},
\]
using zero at zero mass. In the original time units replace the
rates of the right and left jumps of each live particle there by
\[
 \tfrac c2\exp\{H^N_\pm/(cN)\},\qquad
 \tfrac c2\exp\{-H^N_\pm/(cN)\},
\]
respectively. Leave all other rates, including those after death,
unchanged. In particular
\begin{equation}\label{eq:budget}
 d^N(s,C)|H^N_\pm(s,C)|^2\le U_{\pm,j}(s,C) h_{\pm,j}(s,C)^2 .
\end{equation}

Write $Q_{N,j}$ for this law. For fixed $j$,
\begin{equation}\label{eq:ll}
 N^{-1}\log(dQ_{N,j}/d\PP)\le I+o_{Q_{N,j}}(1).
\end{equation}
Here are details of the likelihood calculation. For a multiplier
$e^z$ of a jump intensity $\lambda$ the density is the exponential
of the sum of $z$ at jumps minus the integral of
$\lambda(e^z-1)$. Only finitely many sites are affected at fixed
$N,j$. The product of these jump factors is a true martingale
conditional on the initial data. Indeed the integral of the sum of
$\lambda(e^z-1)^2$ is deterministically bounded by $C_j N$ by
\eqref{eq:budget} with the time factor $N^2$. Comparing the square
of the stopped density with the exponential for multiplier $e^{2z}$
gives a uniform second moment bound at fixed $N,j$ and removes
localization. Compensation under the changed law gives the stated
new rates. The centered part of the log density for the jumps has
variance $O_j(N)$ under that law by the same estimate. Its predictable
part integrates $\lambda(e^z z-e^z+1)$, which after division by $N$
and summation over the two directions is bounded above by the
current term of \eqref{eq:cellcost} plus $O_j(N^{-1})$.
The initial log likelihood divided by $N$ converges in probability
to the initial term by independence and Riemann summation. This
proves \eqref{eq:ll}.

\subsection{Passage to the limiting current}

Suppose an open neighborhood $O$ of $u$ has, for arbitrarily large
$j$, a sequence $N\to\infty$ on which
$Q_{N,j}(Y^N\notin O)$ is bounded below by a positive constant,
possibly depending on $j$. We derive a contradiction.

For each such fixed $j$, impose also the initial law of large
numbers and the weak charge equation with these new jump rates,
up to errors tending to zero on a countable dense family of tests.
The latter follows by compensation. More explicitly, stop when
the integrated scaled live mass on the compact spatial support
enlarged by one exceeds a fixed bound. The variance of the scaled
martingale up to that time is $O_j(1/N)$, since a jump changes the
scaled test by $O(N^{-2})$ and the integrated rate is $O_j(N^3)$.
The masses are tight under $Q_{N,j}$ by \eqref{eq:ll} and the
exponential bounds of Section~\ref{sec:rare}, so the stopping can
be removed. Taylor expansion leaves the diffusion terms and the
drift $H^N_\pm$ against the corresponding live measures. The
reaction contributions to the signed equation cancel.

By \eqref{eq:ll} the intersections of these events and the
likelihood bound can be taken with original cost at most $I$.
Apply the extraction in the proof of Theorem~\ref{th:ldp} to
obtain a path $v_j\notin O$ with initial value $m_j$ in the class
of \eqref{eq:euler}. Let $P_j$ denote spatial averaging on the
cells at each time. The signed equation of $v_j$ has current
$F_{+,j}-F_{-,j}$, where
\begin{equation}\label{eq:cellflow}
 F_{\pm,j}=h_{\pm,j}
       \min\{1,U_{\pm,j}/P_j((v_j)_\pm)\}\,(v_j)_\pm .
\end{equation}
Indeed the live cell masses converge at each positive time since
there are no time atoms of deaths there and the position laws have
densities. At a zero cell mass the whole integral over that cell
tends to zero. The local mass bounds justify time integration.
The use of pre-jump values has no effect on these integrals.

The extracted pair of currents in \eqref{eq:euler} may be taken
to be precisely \eqref{eq:cellflow}. Their signed differences have
the same spatial derivative and therefore differ at most by a
function of time. The average absolute value of either signed
current on $[0,1]\times[-R,R]$ is $O(R^{-1/2})$ by the unit mass
and energy bounds, including \eqref{eq:budget} in the limit.
Hence the difference vanishes. Segregation and the zero convention
identify the individual currents.

The limiting marked measures for these $j$ have uniformly tight
weighted masses by \eqref{eq:entpath}, using the fixed bound $I$.
For example the test $LH\ind_{K^c}$ and increasing compact path
sets give this directly. Extract a further subsequence as $j$
increases. It gives $v_j\to v$ in $\cX$, where $v\notin O$,
$v(0)=u(0)$, and the limit has the same segregation and trace
properties. Indeed strict order reversals before both marks form
open events for pairs of paths, so their exclusion passes to the
weak limit, and the free marginal still satisfies
\eqref{eq:entpath}. The losses are uniformly bounded after zero
by the initial positive mass estimate. On positive times they are
read from the limiting marks.

We claim that
\begin{equation}\label{eq:cellstrong}
 \omega(v_j-v)\longrightarrow0\quad\text{in space-time }L^2 .
\end{equation}
Use \eqref{eq:energyflow} for the difference $w=\omega(v_j-v_k)$
of two charges, with currents from \eqref{eq:cellflow}. The unit
mass and action bounds give weighted currents in $L^2_s L^1_x$
uniformly, and \eqref{eq:boundU} bounds $\omega v_j$ uniformly in
$L^2$. For $g=G*w$ or $G'*w$ and $V=(v_j)_\pm$ or $(v_k)_\pm$,
\[
 \iint\omega^2 V|g|^2
 \le C\sup_s\|w(s)\|_{-1}
          \int_0^1\|\omega V(s)\|_2\|w(s)\|_2\dd s=o(1)
\]
by the convolution bounds used in Lemma~\ref{lem:vanish}.
Cauchy--Schwarz with the action shows that the integrated current
errors tend to zero. The other right-hand terms and initial energy
also tend to zero. This proves \eqref{eq:cellstrong}.

The spatial averages of \eqref{eq:cellflow} are
\[
 P_j F_{\pm,j}=J_{\pm,j}
       \min\{1,P_j((v_j)_\pm)/U_{\pm,j}\}.
\]
They converge in local $L^1$ to \eqref{eq:capflow}. Indeed the
averaged densities tend locally in $L^1$ to $v_\pm,U_\pm$,
and $J_{\pm,j}\to J_{U_\pm}$ in local $L^1$. At a zero target
density use the bound $|J_{\pm,j}|$ and $J_{U_\pm}=0$.
Testing $F_{\pm,j}$ instead of its average costs $o(1)$ against
smooth compactly supported functions by the cell width and the
uniform local $L^1$ bounds. Thus the individual equations pass to
the limit with precisely \eqref{eq:capflow}, first away from zero
and then to zero by the continuous traces and integrability.
Proposition~\ref{prop:match} gives $v=u$, the contradiction.

Consequently for some fixed $j$, $Q_{N,j}(Y^N\in O)\to1$.
By \eqref{eq:ll} the lower limit of $N^{-1}\log\PP(Y^N\in O)$
is at least $-I$. Taking the infimum of costs proves the open-set
bound in Theorem~\ref{th:ldp}. To see that the rate is good, let
$\cI(u_i)\le L$ and take increasing $N_i$ for which the probability
of the $1/i$ ball about $u_i$ is at least
$\exp(-(L+1/i)N_i)$, by the open-set bound. The upper-bound
extraction on these events gives a convergent subsequence of $u_i$
with limit of cost at most $L$. This proves compactness of each
sublevel set and completes the theorem.

\section{The survival exponent at a fixed bias}\label{sec:fixed}

Define the positive-terminal cost
\begin{equation}\label{eq:fixed}
 \mathcal R=\inf\{\cI(u):
     \langle u(1),\zeta\rangle>0\ \text{for some }\zeta\in\cD_+\}.
\end{equation}
All quantities in this variational problem are deterministic.
The full time horizon is free to carry both charges and currents.
A positive terminal value can be required in any prescribed
nonempty open interval by spatial translation and localization
of the test.

\begin{theorem}\label{th:fixed}
For the Poisson and sign laws on the line, at any fixed positive
bias and positive jump rates,
\[
 0<\mathcal R<\infty,\qquad
 \lim_{t\to\infty}\frac{-\log\rho(t)}{\sqrt t}
       =\mathcal R\qquad(\kappa=\infty).
\]
At each finite $\kappa>0$, the upper limit is at most $\mathcal R$.
\end{theorem}

\begin{proof}
For a path in \eqref{eq:fixed}, choose the test and then
$\theta>0$ so that the pairing exceeds $2\theta$.
This is an open condition in $\cX$. By Theorem~\ref{th:ldp}
and the interpolation estimate in its proof, the original
empirical charge paired with $\zeta$ exceeds $\theta$ at cost
at most $\cI(u)$ when the latter is finite. Its positive part
is bounded by $\langle A^N_1,\zeta\rangle$, of expectation at most
$C_\zeta\rho(N^2)$ by translation invariance. This proves the
upper limit bound for every reaction rate.

For instantaneous reaction set
$L=\liminf_{N\to\infty} -N^{-1}\log\rho(N^2)$, which is positive
and finite by Theorem~\ref{th:rates}. Along a sequence attaining
it the probability of $A_{N^2}(0)>0$ has cost at most $L$ by the
free count truncation in Section~\ref{sec:exact}. For each $\eta>0$
Proposition~\ref{prop:amplify} gives a test and $\theta>0$ on a
subsequence. The interpolation error is superexponentially small.
The closed-set bound applied to the terminal pairing at least
$\theta/2$ therefore gives $\mathcal R\le L+\eta$. Letting $\eta$
decrease to zero proves all the assertions.
\end{proof}

The macroscopic action is the same for every positive reaction rate.
The use of instantaneous reaction in the equality is confined to the
amplification argument. A single particle making many rapid crossings
has no mass in the charge path, so the exclusion of crossings between
two sets of positive limiting mass in Proposition~\ref{prop:rare}
does not give the corresponding statement for this particle at
finite reaction rate.

\section{Polarization of a signed transport problem}\label{sec:polar}

We now take the Poisson initial law and a common speed $c=a=b$.
We will prove that the constant in Theorem~\ref{th:fixed} then
holds also at finite reaction rate. The difficulty is a possible
rapid crossing of a region occupied by the majority. We replace a
moving sequence of regions having little majority mass by a single
stationary region. This requires rearranging a whole evolution.

For independent moving traps the relevant comparisons include the
Wiener sausage inequality of Peres and Sousi~\cite{PS} and the
rearrangement theorem of Drewitz, Sousi and Sun~\cite{DSS}. In
our setting each time step cancels the common part of two arrival
measures. Even the surviving mass in a reflected pair can change
when one rearranges its two colours. We allow surplus favourable
charge at each step and recover the exact evolution after solving
the resulting convex problem.

\subsection{The grid problem}

Use a finite grid $0=t_0<t_1<\cdots<t_n=1$. Let $P_i$ be the
heat kernel with variance $c(t_{i+1}-t_i)$. A grid evolution
consists of signed densities $u_i$ and transition kernels $K_{i,C}$
for each colour $C=A,B$. Write $\epsilon_A=1,\epsilon_B=-1$
and $U_{i,C}=(\epsilon_C u_i)_+$. Require
\begin{equation}\label{eq:grid}
 u_{i+1}=\sum_C\epsilon_C U_{i,C}K_{i,C}.
\end{equation}
On the right the two arrival measures are subtracted, so any
overlap cancels. With $D$ the relative entropy of probabilities,
the grid cost is
\begin{equation}\label{eq:gridcost}
 \int\ell(u_0)\dd x+
 \sum_{i<n,C}\int U_{i,C}(x)D(K_{i,C}(x,\cdot)\Vert P_i(x,\cdot))\dd x .
\end{equation}
Assume finite cost and bounded mass on unit intervals at each time,
for the absolute value of the charge. We also use disjoint copies
of the line, with the free kernels acting within each copy and
costs added.

\begin{lemma}\label{lem:grid}
The values of any evolution of finite action \eqref{eq:dynact}
on the grid admit kernels in \eqref{eq:grid} with grid cost at most
the action.
\end{lemma}

\begin{proof}
For one step $[s,t]$ and colour $U$, take the desired arrival measure
to be
\[
 \xi=U(t)+\int_{(s,t]} P_{t-r}^*\,\mu(\dd r,\cdot),
\]
where $P_v$ in this display denotes the heat semigroup of speed
$c$. The two extra terms cancel in the charge. For a smooth compact
test $f$ use $g(r)=\log P_{t-r}e^f$ in \eqref{eq:euler}. The equation
$g_r+\tfrac c2 g_{xx}=-\tfrac c2 g_x^2$, Young's inequality and
$g(r)\ge P_{t-r}f$ give
\[
 \langle \xi,f\rangle-\langle U(s),\log P_{t-s} e^f\rangle
 \le \int_s^t\!\int J_U^2/(2cU) .
\]
Cutoffs are justified by the Gaussian decay outside the support,
the mass and current bounds, and finiteness of the loss measure.

We give the entropy duality details used here and below. With
prescribed nonnegative source $m$ of bounded mass per unit interval
and a fixed Gaussian step $P$, the plans $m(\dd x)K(x,\dd y)$
with $\int D(K\Vert P)\dd m\le L$ form a compact set for local weak
convergence, with both marginals continuous. Indeed on bounded
starting intervals entropy gives tightness in the destination.
For a bounded destination interval $F$, the mass sent there from
$|x|>R$ is at most
\[
 \frac{1}{q}\left(L+(e^q-1)\int_{|x|>R} P(x,F)m(\dd x)\right)
\]
for any $q>0$. Send $R$ and then $q$ to infinity. Lower
semicontinuity follows by taking the supremum of
\[
 \int f(x,y)m(\dd x)K(x,\dd y)
      -\int \log\int e^{f(x,y)}P(x,\dd y)\,m(\dd x)
\]
over continuous compact tests. This expression for conditional
entropy follows by truncating the log density, first on bounded
starting intervals, then using approximation by continuous functions.
These arguments also allow variable sources dominated by a fixed
measure $m$, with the actual source used in both terms. They work
on half-lines and on finitely many copies as well.

If the desired arrival were impossible within a given cost, separate
the point consisting of that arrival and cost from the closed
convex epigraph of attainable arrival and cost. We use the weak
topology of integration against continuous compact tests on the
marginals. Compact sublevels prove closedness. The multiplier of
cost can be taken strictly positive, since if zero it can be
increased slightly while retaining strict separation by
nonnegativity of cost. After normalization this would contradict
the displayed inequality for some $f$, by exponential tilting of
$P$ with $f(y)$. Continuous compact tests follow by uniform
approximation. This proves the lemma, including attainment at the
budget. Equivalently one can separate on finitely many tests and
then use compactness.
\end{proof}

\subsection{Two-point comparison}

Pair points by reflection in a fixed point of the line, choosing
one half-line as the preferred side. We also allow pairing identical
points in two copies of the line with one preferred copy. Denote
the preferred and other members of each pair by $+$ and $-$.
Their common coordinate $x$ is the distance from the reflection
point or the coordinate in the copy. For any signed density define
its pair sum and difference by $S=u^++u^-$, $V=u^+-u^-$, where
superscripts here label sides.

\begin{proposition}\label{prop:polar}
There is a grid evolution of no greater cost with the same pair
sums and with pair differences at least $|V|$ at every time.
In particular on the preferred side its $B$ density is at most
the smaller of the two original $B$ densities, pointwise almost
everywhere.
\end{proposition}

\begin{proof}
Orient each colour so that the favourable side is the physical
$+$ side for $A$ and the physical $-$ side for $B$. A unit of
either colour on its favourable side contributes $+1$ to the pair
difference. Let $m_C$ be the sum of the two masses of colour $C$
at a given pair and time, and put $M_0=m_A+m_B$. In this proof
the dependence of node variables on $i,x$ is suppressed. We have
\[
 M_0=\max(|S|,|V|),\qquad S=m_A-m_B .
\]
The reference transition to the same orientation or the opposite
one has respective densities $p(x,y)\ge q(x,y)$, by reflection of
the Gaussian kernel. For two copies $q=0$.

First relax the equations. Preserve the prescribed $m_C$ at
each node and choose a source difference $d$ with
\[
 |V|\le d\le M_0.
\]
If there is only one colour, its two orientation masses are
$(M_0+d)/2,(M_0-d)/2$. If both occur, $d=M_0$ and each is
entirely favourable. Thus all source masses depend affinely on
$d$. At every node after time zero the incoming signed sum must
equal $S$, and the incoming difference need only be \emph{at least}
$d$. Use \eqref{eq:gridcost} for these sources and their outgoing
kernels. The initial cost at a node is
\[
 C_0(d)=\ell((S+d)/2)+\ell((S-d)/2).
\]
We show the relaxed cost is at most the original cost $I$.

For every node after time zero let $\theta$ be a real multiplier
for the signed sum and $\lambda\ge0$ a multiplier for the difference,
both continuous and compactly supported in the pair coordinate.
It suffices to show that the supremum, over the indicated sources
and arbitrary transition kernels, of
\begin{equation}\label{eq:pay}
 \sum_{i=1}^n\int\{\theta(S_{\rm in}-S)+
                  \lambda(V_{\rm in}-d)\}\dd x
            -\text{cost}
\end{equation}
is at least $-I$. Indeed failure of feasibility
would give a strict separating inequality in the opposite direction.
Use the epigraph argument of Lemma~\ref{lem:grid}, allowing arbitrary
nonnegative slack subtracted from $V_{\rm in}-d$. Closedness follows
from the same compact sublevels, since the sources are dominated
by $M_0$, their constraints are weakly closed, and the convex
initial integral is lower semicontinuous. In a converging family
with bounded cost the slack measures are locally bounded by the
incoming masses and the tested differences. The sign of the slack
forces the indicated sign of $\lambda$.

At a source the optimized contributions of a unit particle in
favourable and unfavourable orientation to the next-time reward
minus its transition entropy are the two log partition functions
$g_C+b_C,g_C-b_C$. Explicitly their exponentials are
\begin{equation}\label{eq:pairz}
 \int e^{\epsilon_C\theta(y)}
       \big(p(x,y)e^{\pm\lambda(y)}+q(x,y)e^{\mp\lambda(y)}\big)
       \dd y .
\end{equation}
In this formula the potentials are at the next time. In particular
$b_C\ge0$. Use $g_C=b_C=0$ at the terminal time. This optimization
follows by exponential tilting and separates over all sources.
The log partition functions are bounded with Gaussian tails and
the tilted kernels have finite integrated entropy.

We compare \eqref{eq:pay} to the original evolution tested with
other, possibly signed, multipliers $\theta',\lambda'$. Construct
them backwards in time so that
\begin{equation}\label{eq:dualpair}
 |\lambda'|\le\lambda,\qquad
 |\theta'-\theta|\le L(\lambda)-L(\lambda'),\qquad
 L(r)=\log\cosh r .
\end{equation}
These inequalities imply for the corresponding primed log
partition functions that
\begin{equation}\label{eq:dualstep}
 g'_C+L(b'_C)\le g_C+L(b_C),\qquad
 g'_C+|b'_C|\le g_C+b_C.
\end{equation}
For the first compare the sums of the two exponentials in
\eqref{eq:pairz}. For the second write the integrand as
$2q e^{\epsilon_C\theta}\cosh\lambda+
 (p-q)e^{\epsilon_C\theta\pm\lambda}$.
Use $L(\lambda)-L(\lambda')\le\lambda-|\lambda'|$.

At each node after time zero we show that the optimized local
contribution with $d\in[|V|,M_0]$ dominates the contribution with
the original source masses and the primed potentials, even with
optimized outgoing kernels on the latter side. If both colours
occur, take $\theta'=\theta$ and
$\lambda'=\sgn(V)\lambda$. Then $\lambda' V=\lambda M_0$ and
\eqref{eq:dualstep} proves the comparison. At a zero node take
$\theta'=\theta,\lambda'=0$.

For a single colour suppress $C$ and put $z=|b'|$. Set
\[
 l=\lambda-\min\{(\lambda-z)_+,(b-z)_+\},\quad
 \Delta=L(\lambda)-L(l),\quad
 \theta'=\theta+\epsilon_C\Delta .
\]
Take $\lambda'$ of magnitude $l$ and sign equal to that of $V$,
either sign when $V=0$. Conditions \eqref{eq:dualpair} hold.
Dividing by $M_0$ and putting $r=|V|/M_0$ reduces the comparison to
\begin{equation}\label{eq:dualalg}
 g'-g-\Delta+r(z-l)
   \le\max_{r\le s\le1}s(b-\lambda).
\end{equation}
If $z\ge b$, use $l=\lambda$, $g'-g\le b-z$ and
$b-z+r(z-\lambda)\le r(b-\lambda)$.
If $z<b$ and $\lambda\le z$, the same bound and $r\le1$ apply.
If $z<\lambda\le b$, then $l=z$ and the left side is at most
$L(b)-L(\lambda)\le b-\lambda$. Finally if $z<b<\lambda$,
$l=\lambda-b+z$ and convexity gives
$\Delta\ge L(b)-L(z)\ge g'-g$. This proves \eqref{eq:dualalg}.
All primed multipliers are bounded measurable with compact support,
which suffices for testing the original evolution.

At time zero there is no incoming constraint. For two colours
the two initial costs are equal since the charges are merely
interchanged, and \eqref{eq:dualstep} applies. For one colour
we must check
\begin{equation}\label{eq:dualinit}
 \max_{r\le s\le1}\{s b-C_0(M_0s)/M_0\}
 \ge g'-g+r z-C_0(M_0 r)/M_0 .
\end{equation}
If $z\ge b$, take $s=r$ and use $g'-g\le b-z$. For $z<b$ use
the Poisson formula
\[
 \ell''(y)=1/\sqrt{y^2+4\alpha\beta}\le1/|y|,
 \qquad C_0'(M_0s)\le\operatorname{arctanh}(s)
     \quad(0\le s<1).
\]
The second inequality follows by integrating the first between
the two same-sign charges. As the argument $b$ increases from $z$
to its given value, a maximizer in \eqref{eq:dualinit} is at least
$\tanh b$ at the current argument. Thus the maximum increases by
at least $L(b)-L(z)$, by integrating its almost-everywhere derivative.
This proves the inequality by \eqref{eq:dualstep}. Equivalently
use $s=\max(r,\tanh b)$ and the derivative bound.
All local choices are measurable. The extra initial cost in this
last choice is integrable by the same derivative bound and the
Gaussian tails of $b$.

Summing the comparisons proves the required bound on
\eqref{eq:pay}. For the original sources and kernels the primed
constraint terms sum to zero, since a cancelled pair contributes
zero to both the sum and the difference. Hence the relaxed problem
has a solution of cost at most $I$.

We finish by removing the slack. Suppose at some time the actual
incoming charge has the prescribed pair sum and a difference at
least the planned $d$. This holds initially by taking the chosen
initial sources. At each node the change from the planned sources
after cancellation consists of moving some mass of one colour
from unfavourable to favourable orientation and, if necessary,
adding equal masses of the two favourable colours. Indeed increasing
$d$ at fixed $S$ first moves mass to the favourable side until
only one orientation remains, then adds a favourable pair.

Retain the planned kernels on unchanged masses. For the moved
mass keep its planned radial destination law and change its
conditional probability $p_0$ of favourable arrival to
$\max(p_0,1-p_0)$. The radial reference law is unchanged. The
reference probability for the old orientation is $q/(p+q)\le1/2$
and for the new orientation is $p/(p+q)\ge1/2$. Consequently the
conditional entropy cannot increase, by reflection if $p_0\le1/2$
and by comparison of the two Bernoulli likelihoods otherwise.
The statement includes $q=0$ by the finite-cost condition.
Send any additional pair by the free kernels. They give zero
signed sum at each destination because the speeds are equal,
and a nonnegative difference because $p\ge q$. Mixing kernels
on the same source can only decrease cost. These operations
preserve the next pair sums and can only increase the incoming
differences. Induction gives \eqref{eq:grid} at no additional
cost. The mass bounds per unit interval persist at each step,
by the tail estimate in Lemma~\ref{lem:grid} and finite grid length.
\end{proof}

\section{Fine grids and a stationary line}\label{sec:gridlimit}

In this section $t_i=i/n$ and $r_n=\gamma/\sqrt n$ with fixed
$\gamma>0$. We first establish compactness without a spatial
constraint, then use a small-mass condition on the grid.

\begin{proposition}\label{prop:gridlimit}
Suppose the grid costs on a single line are bounded above by $L$ as
$n\to\infty$. Along a subsequence there is a charge evolution $u$
of action at most $L$ to which the step functions
$u_{\lfloor ns\rfloor}$ converge in local space-time $L^1$.
If moreover, with a fixed $C_1$,
\begin{equation}\label{eq:gridsmall}
 \sum_{i=1}^{n-1}
 \min\left\{r_n,\int_{-r_n}^{r_n}(u_i)_-\dd x\right\}\le C_1,
\end{equation}
then its negative part $B$ satisfies
\begin{equation}\label{eq:zerotrace}
 \lim_{r\downarrow0}\frac{1}{2r}
       \int_0^1\!\int_{-r}^r B(s,x)\dd x\dd s=0 .
\end{equation}
\end{proposition}

\begin{proof}
We construct path measures rather than random particle systems.
Use the two initial Poisson intensities tilted to give charge $u_0$
as in Section~\ref{sec:control}. Mark as dead at zero the common
amount, using a survival probability for each colour given the
starting position. From each live position at time $t_i$ use
$K_{i,C}$ for the endpoint and the ordinary Brownian bridge of
speed $c$ in between. At each subsequent grid time mark the common
arrival mass as dead, again using survival probabilities given
the position. Thus the live measures just after cancellation are
precisely $U_{i,C}$. Continue after the first death by ordinary
Brownian motion, and write $\tau=\infty$ for the surviving paths.
The resulting marked measures are denoted by $M_{n,C}$ and their
free marginals by $\nu_{n,C}$.

The reference measures are the homogeneous Brownian measures $P_C$
of Section~\ref{sec:rare}, with the same conditional marking rule at
the grid times and ordinary Brownian steps throughout. In particular
the death mark is a stopping time after including independent
uniform variables for the decisions. The sum of the relative
entropies of the two marked measures with respect to these references
is exactly the grid cost, using the entropy of measures
\[
 \mathfrak H(\nu\mid P)=\int(f\log f-f+1)\dd P,\qquad f=d\nu/dP .
\]
This follows by conditioning on the starting position and the
successive steps. The two initial entropy integrands sum to
$\ell(u_0)$, only live steps pay conditional entropy, and the
bridges and marking rules contribute zero. One can first restrict
the starting position to bounded intervals and then increase them.
Projection to the free paths can only decrease entropy.

As in Section~\ref{sec:rare}, take weak limits of $HM_{n,C}$ and
divide by $H$. The free marginals of the limits satisfy the same
entropy bounds. Their live measures have the unit mass and weighted
square integrability bounds of that section. The limiting charges
are continuous in $\cX$ by the stopped-position argument, because
each death has the same location measure for the two colours.
Also at each time in each grid evolution the difference of the
\emph{free} measures equals the charge. Indeed the extensions
after every death have a common heat kernel. This is where equality
of the speeds is important.

\paragraph{Strong convergence at grid times.}
Suppress the colour and let $f_{n,i}$ be the free density at $t_i$.
Let $e_{n,i}$ be the conditional entropy cost on step $i$ in the
marked construction, so $\sum_i e_{n,i}\le L$. For $k\le i$ the
entropy of $f_{n,i}$ relative to $P_{k/n}^* f_{n,i-k}$ is at most
$\sum_{j=i-k}^{i-1}e_{n,j}$. In fact start with the same joint
past at $t_{i-k}$ and replace the subsequent steps by Brownian
ones with the same marking rules, then project to the endpoint.
Here $P_s$ is the speed-$c$ heat semigroup. Both masses on a
bounded interval $I$ are uniformly bounded. The inequality
$(z-1)^2\le2(z+1)(z\log z-z+1)$ thus gives
\[
 \frac1n\sum_{i=k}^{n-1}
 \|f_{n,i}-P_{k/n}^* f_{n,i-k}\|_{L^1(I)}
 \le C_I\sqrt{kL/n}.
\]
Take $k=\lfloor n h\rfloor$ for fixed $0<h<1$.
For $s>h$ the smoothed densities with $i=\lfloor ns\rfloor$
converge locally in space to $P_h^* f(s-h)$, with $f$ the free
density of the limiting measure. This follows by weak convergence
of the weighted path measures, continuity of path evaluation
at converging times, and the uniform unit mass bound for the
Gaussian tails. The smoothed densities are locally bounded for
fixed $h$. Letting $h\downarrow0$ gives local space-time $L^1$
convergence of the step densities to $f$ by continuity of
translations and spatial heat approximation. The omitted initial
time interval has uniformly small mass.

Taking differences shows the asserted strong convergence of the
step charges. Their positive and negative parts converge strongly
as well. They are the limiting live densities almost everywhere.
Indeed evaluating paths and their live indicators at the preceding
grid time gives the same occupation limit, by path continuity
and the fact that a single mark changes the indicator at only
one time. In particular there is segregation almost everywhere.

\paragraph{Traces and action.}
Any finite submeasure of an absolutely continuous Brownian path
law has one-time densities continuous in $L^1$ as functions of
time. To see this, approximate its density relative to stationary
Brownian measure by bounded continuous cylinder functions with
compact starting support. For these functions the assertion follows
from the heat kernels and strong continuity of the heat semigroup
in $L^1$, also across the finitely many cylinder times. The
approximation error bounds the error of every marginal.
Locally the same assertion holds after restricting to paths visiting
a fixed compact interval, a finite measure. At $s>0$ apply it to the
submeasure with $\tau\ge s$. The live densities just before $s$
then converge locally in $L^1$ to its density at $s$, since the
mass of intermediate deaths near $s$ from the left tends to zero.
The two limits are disjoint by almost-everywhere segregation.
They cannot contain a common nonzero death measure at $s$. This
proves absence of positive-time atoms. Using paths with $\tau>s$
gives right continuity, including at zero. Thus the required traces
and segregation hold throughout.

To recover the action, for each colour test the marked entropy
with
\[
 \epsilon_C q(X_0)+\phi(m,X_m)-\phi(0,X_0)
 -\int_0^m\!\big(\phi_s+\tfrac c2\phi_{xx}
                     +\tfrac c2\phi_x^2\big)(s,X_s)\dd s,
 \qquad m=\min(\tau,1),
\]
using a common initial test $q$ and separate smooth compact tests
$\phi$. Under the reference measure the conditional mean of the
exponential given $X_0$ is $e^{\epsilon_C q(X_0)}$ by the stopped
Brownian exponential martingale. These test functions divided by
$H$ are bounded and continuous. Use the entropy inequality and
pass to the limit. Maximizing the resulting joint bound as in
Section~\ref{sec:ldp} gives the equations, finite positive-time
loss and total action at most $L$.

\paragraph{Occupation at the origin.}
Write $L_t(X)$ for the density at zero of Brownian occupation time
up to $t$ with respect to space, so the usual semimartingale local
time is $cL_t$. For any fixed $0<t<1$ put
\[
 Z_{n,t}=\frac1n\sum_{1\le i\le nt}
       \frac{\ind_{\{|X_{i/n}|\le r_n\}}}{2r_n}.
\]
Under Brownian measure with Lebesgue initial measure,
$Z_{n,t}\to L_t$ in $L^2$. Here is the second moment argument.
Write $g_r=\ind_{[-r,r]}/(2r)$. For $s<s'$ the product integral
of $g_r(X_s)$ and $g_{r'}(X_{s'})$ equals
$\langle g_r,P_{s'-s}g_{r'}\rangle$, bounded by
$C(s'-s)^{-1/2}$ and tending to the heat kernel at zero as the
widths decrease. In the discrete square the equal-time contribution
is $O((nr_n)^{-1})$. Both the double sum off the diagonal and the
mixed sum and integral with continuous occupation therefore converge
to the same double integral as the continuous square, since lags
below $h$ cost $O(\sqrt h)$ off the diagonal. This proves the
claim, using the continuous Brownian occupation density formula.

Omit first the indices in \eqref{eq:gridsmall} for which the
integral is at least $r_n$. There are at most $C_1/r_n$ such
indices. Their contribution to $Z_{n,t}$ tends to zero in
$L^1$ of the Brownian reference measure by stationarity. For
the remaining sum its integral on $\{\tau>t\}$ under $M_{n,B}$
is at most $C_1/(2nr_n)$ by \eqref{eq:gridsmall}. Sets of free
paths of vanishing reference measure have vanishing mass uniformly
under $\nu_{n,B}$ by the entropy bound. It follows that for every
$\epsilon>0$,
\[
 M_{n,B}\{\tau>t,\ L_t>\epsilon\}\longrightarrow0.
\]
This also holds for the limit measure in the sense that the
corresponding mass there is zero. Indeed approximate the free path
event in reference measure by bounded continuous tests between
zero and one with bounded starting support. The errors transfer
uniformly by entropy and the mark has no atom at $t$. The event
has finite reference mass by the first moment of $L_t$.

Use rational $t$ and continuity of local time. Almost every limiting
$B$ path has $L_m=0$, and hence does not hit zero before $m$,
by the strong Markov property and immediate increase of Brownian
local time from zero. To deduce \eqref{eq:zerotrace}, the full
occupation averages $\int_0^1 g_r(X_s)\dd s$ are uniformly
integrable under the limiting free measure. In fact under the
reference law the integral of the exponential of $q$ times this
average minus one is uniformly bounded for every $q>0$. In its
power series order the times, integrate the first density by
stationarity and bound each succeeding transition by $C$ times
the inverse square root of the time gap. The resulting series
is bounded by
$\sum_{k\ge1} (C'q)^k/\Gamma(1+(k+1)/2)$.
The entropy inequality on tails, first at fixed $q$ and then with
$q$ arbitrarily large, proves the required uniform integrability.
For $r\le1$ these averages vanish off the set of paths visiting
$[-1,1]$, of finite measure. The mass of such paths starting
outside $[-R,R]$ tends to zero by the Brownian maximum bound
and the entropy inequality. Integrate the stopped occupation averages, which tend
to $L_m=0$, to get \eqref{eq:zerotrace}.
\end{proof}

\section{The exponent at finite reaction rates}\label{sec:finite}

\begin{theorem}\label{th:finite}
For the Poisson law in dimension one with $0<\alpha<\beta$ and
$a=b>0$, at every fixed reaction rate $0<\kappa\le\infty$,
\[
 \lim_{t\to\infty}\frac{-\log\rho(t)}{\sqrt t}=\mathcal R .
\]
In particular, the value at every finite positive reaction rate
equals the value for instantaneous annihilation.
\end{theorem}

\begin{proof}
By Theorem~\ref{th:fixed} it suffices to prove
$\mathcal R\le L$ for
$L=\liminf_{N\to\infty}-N^{-1}\log\rho(N^2)$ at a fixed finite
positive rate. We first extract the grid constraints forced by
a surviving tag. The location of this tag is allowed to change
arbitrarily between successive windows.

\paragraph{A sequence of windows.}
Along a sequence attaining $L$ choose a label initially at the
origin whose survival through $N^2$ has cost at most $L$, with the
label allowed to depend deterministically on $N$. Indeed the
expected number of surviving labels from the origin is $\rho(N^2)$
by translation invariance. Truncating the initial number at $N$
costs a superexponentially small error in this expectation, so
one of the first $N$ labels suffices.

Fix $n\ge2$ and write $t_i=i/n$, $r=1/\sqrt{2n}$. For each
$i=1,\ldots,n-1$ prescribe a possible position $Ny_i$ of the
tag at the \emph{end} of $[t_i,t_{i+1}]$. Put
\[
 d_i=\min\{\lfloor rN\rfloor,
      N B^N_{t_i}([y_i-r,y_i+r])\},\qquad
 D_i=N\mu^N([t_i,t_{i+1}]\times[y_i-Mr,y_i+Mr]).
\]
Given the history at $t_i$, the conditional probability of
simultaneous survival of the tag through this window, the prescribed
endpoint and $D_i<c_1d_i$ is at most
\begin{equation}\label{eq:gridbad}
 C\exp(-c_2 d_i)
\end{equation}
for fixed positive constants independent of $n$ and the positions,
when $N$ is sufficiently large for $n$. This is the test of
Lemma~\ref{lem:lastwindow} before the union over candidates.
In the first half of the window put the free continuations of
any $d_i$ of the nearby $B$ particles through the transition in
that proof. In the second half the exceptional probability for
the tag with the given endpoint is at most $C e^{-c_3rN}$,
regardless of its starting position. On the complement, conditional
on the tag path, each of the $d_i$ tests has probability bounded
below of success, independently over the free continuations and
pair clocks. On survival each success costs a distinct death in
the indicated box. Chernoff's bound and $d_i\le rN$ give
\eqref{eq:gridbad}.

Call the indices with $D_i<c_1d_i$ bad. For fixed endpoints and
any given subset of indices, iterate \eqref{eq:gridbad} using
that $d_i$ is known at the start of its window. The probability
of survival with these endpoints, all the specified indices bad,
and their $d_i$ summing to at least $KN$, is bounded by
$\max(1,C)^n e^{-c_2 KN}$. This follows also by inserting
$e^{c_2d_i}$ at each specified step before conditioning.
The tag has at most $N^3$ jumps except with superexponentially
small probability. For fixed $n$ the number of endpoint lists in
this range and choices of subsets is polynomial in $N$. Taking
$c_2 K>L+1$, we may therefore choose a deterministic endpoint list
and a deterministic set of bad indices, possibly depending on $N$,
on events of cost at most $L$ such that
\begin{equation}\label{eq:badtotal}
 \sum_{\rm bad} d_i\le KN,\qquad
 \sum_{\rm good} d_i\le c_1^{-1}\sum_{\rm good}D_i .
\end{equation}

\paragraph{Separated spatial regions.}
Pass to a subsequence with a fixed set of bad indices and with
each difference $y_i-y_j$ converging in the extended real line.
Group the indices with bounded differences. For each group choose
one of its centres as origin and take limits in that translated
frame. Denote the group of $i$ by $l(i)$ and its limiting coordinate
there by $x_i$.

Apply the upper-bound extraction in Theorem~\ref{th:ldp}
simultaneously in these finitely many frames to the events just
chosen. This gives charge evolutions $u^l$ with
\begin{equation}\label{eq:splitbudget}
 \sum_l\cI(u^l)\le L .
\end{equation}
Indeed the tightness and segregation arguments apply separately by
translation. For the joint budget add the translated initial and
jump tests before passing to the limit. Their spatial supports,
even enlarged by one lattice step, are eventually disjoint. Thus
both log moments and jump compensators add, and one joint budget
bounds the sum of the suprema. In particular the sum of all
positive-time loss masses is bounded by $C_\delta L$ by the initial
positive-mass estimate in Section~\ref{sec:ldp}.

At each $t_i>0$ the live counts in the translated intervals converge
to the corresponding mass of $(u^{l(i)}(t_i))_-$ since there are
no positive-time atoms of deaths and spatial densities exist.
The upper limits of $D_i/N$ are bounded by the limiting loss
measures of the indicated closed boxes. The time intervals have
disjoint interiors, so these bounds sum to at most $C_\delta L$.
We conclude from \eqref{eq:badtotal} that
\[
 \sum_{i=1}^{n-1}\min\left\{r,
       \int_{x_i-r}^{x_i+r}(u^{l(i)}(t_i,x))_-\dd x\right\}
       \le K+c_1^{-1}C_\delta L .
\]
In particular this bound is independent of the number of groups
and of $n$.

\paragraph{Rearrangement.}
By Lemma~\ref{lem:grid}, take the grid values of these evolutions
on separate copies of the line at total cost at most $L$.
Apply Proposition~\ref{prop:polar} to pair each further copy in
turn with the first, preferring the first copy. Discard the other
copies. Their costs are nonnegative. We have retained the small
negative-mass bounds at all the indicated centres on a single line.
For every $i$ with $|x_i|>2r/3$ now polarize about $x_i/2$,
preferring the side containing zero. The interval $[-r/3,r/3]$
lies in the preferred half and its reflection lies inside
$[x_i-r,x_i+r]$. Already obtained bounds on the central interval
can only improve in later steps. For $|x_i|\le2r/3$ the indicated
original interval already contains the central one. Thus we obtain
\eqref{eq:gridsmall} with $r_n=r/3$, at cost at most $L$.
Proposition~\ref{prop:gridlimit} gives a path $u$ of action at
most $L$ satisfying \eqref{eq:zerotrace}.

\paragraph{A passage for immediate reaction.}
Use the open-set bound of Theorem~\ref{th:ldp} now for the
instantaneous model. There is a sequence of events of cost at
most $L$ with $Y^N\to u$ on the events, by taking shrinking
balls along a diagonal sequence. Apply the marked extraction with
the neighborhood property of Section~\ref{sec:amplify}. Its limiting
negative density is necessarily $B=u_-$. In this new marked law
the mean of the $B$ occupation average in \eqref{eq:zerotrace}
is its displayed integral. Fatou's lemma and Brownian absolute
continuity therefore give $L_{\min(\tau,1)}=0$ for almost every
$B$ path. Thus these paths can meet the stationary line $x=0$
only at death, apart from a null set. The terminal position of
a survivor has a density, so creates no extra contact there.

The tube construction and modification of Section~\ref{sec:amplify}
now apply with $K=[0,1]\times\{0\}$. Once the contact property and
neighborhood cost are available that argument no longer needs an
original surviving tag. It gives, for every $\eta>0$, a positive
terminal pairing bounded away from zero at cost at most $L+\eta$
on a subsequence. The same closed-set argument as in
Theorem~\ref{th:fixed} gives $\mathcal R\le L+\eta$. This proves
the theorem.
\end{proof}

\subsection{A symmetric minimizing evolution}

The strict positivity in \eqref{eq:fixed} gives an open terminal
condition. In the present case we can replace it with a condition
along the stationary line and obtain an actual minimum.

\begin{corollary}\label{cor:stationary}
Under the assumptions of Theorem~\ref{th:finite},
\[
 \mathcal R=\min\{\cI(u): u_-\text{ satisfies }\eqref{eq:zerotrace}\}.
\]
There is a minimizer for which at every time the charge has an
even density nonincreasing in $|x|$ for $x\ne0$, with limit
$-\delta$ at infinity.
\end{corollary}

\begin{proof}
The last paragraph of the proof of Theorem~\ref{th:finite} gives
$\mathcal R\le\cI(u)$ for every competitor of finite cost. The
construction there gives grid evolutions of cost at most
$\mathcal R$ satisfying \eqref{eq:gridsmall} with fixed
$\gamma,C_1$. Among all such evolutions for each $n$ choose one
within $1/n$ of the supremum of
\[
 \frac1n\sum_{i=0}^{n-1}\int_{\R}\omega(x)u_i(x)\dd x .
\]
The supremum is bounded uniformly by the unit mass estimates from
the free path entropy in Proposition~\ref{prop:gridlimit}. That
proposition gives a subsequential limit of cost $\mathcal R$
satisfying the trace condition.

Fix $y>0$. For all large $n$ polarize about $y$ preferring the
left half-line. This preserves the cost and small-mass upper bounds
since $r_n<y$. The increase of the functional is at least
\[
 \frac1n\sum_{i=0}^{n-1}\int_{x<y}
 (\omega(x)-\omega(2y-x))(u_i(2y-x)-u_i(x))_+\dd x .
\]
It is at most $1/n$. Local strong convergence and strict decrease
of the weight in $|x|$ give $u(s,x)\ge u(s,2y-x)$ almost everywhere
for $x<y$. For $y<0$ use the reflected inequality. For each
rational $y\ne0$ the inequalities pass to every time by testing
against continuous compactly supported nonnegative functions
and using the weak traces. Translation continuity in local $L^1$
then gives all nonzero $y$, and the two limits as $y\to0$ give
symmetry. The resulting reflection inequalities imply monotonicity
on the positive half-line, for instance by comparing averages at
two Lebesgue points reflected into one another. The large-interval
test of Section~\ref{sec:amplify}, used at any time and with both
signs for the initial test, gives mean charge tending to $-\delta$
on dilated intervals. Monotonicity gives the claimed limit.
\end{proof}

\subsection{A two-stage bound at a two-to-one ratio}

For equal jump rates the stationary variational formula improves
the numerical bound in Section~\ref{sec:tilt}. A favourable initial
profile can leave some minority particles near zero for a positive
fraction of the time. We then need to keep the majority out only
for the remaining time.

\begin{corollary}\label{cor:trial}
For Poisson intensities $\beta=2\alpha$ and common jump rate
$c>0$, at every $0<\kappa\le\infty$,
\[
 \lim_{t\to\infty}\frac{\log\rho(t)}{\log S_\delta(t)}
     =\frac{\mathcal R}{\delta\sqrt{8c/\pi}}<0.358141 .
\]
\end{corollary}

\begin{proof}
Scale space by $\sqrt c$ and densities by $\beta$, taking
$c=\beta=1$, $\alpha=\delta=1/2$. Indeed under the inverse change
the charge, current and loss per unit length scale by
$\beta,\beta\sqrt c,\beta$, respectively, and both the action and
the trap prediction scale by $\beta\sqrt c$.
Set $s=17/25$, $v=9/10$, $w=v+s$, $T=1-s$ and take
\[
 u(t,x)=-\tfrac12+\tfrac12\sqrt{w/(v+t)}
                 \exp\{-x^2/(2(v+t))\},\quad 0\le t\le s .
\]
This is unforced heat evolution. Its two parts satisfy
\eqref{eq:euler} with zero currents and common nonnegative loss,
by convex approximation to the positive and negative parts or
direct differentiation. The loss is finite by integration of the
positive part. The centre stays positive until $s$, when only
$B$ remains with density $b_0(x)=(1-e^{-x^2/(2w)})/2$.

For the last interval use Brownian motion from each $x\ne0$
conditioned to avoid zero up to time $T$. With
$p(y)=\sqrt{2/\pi}\int_0^y e^{-z^2/2}\dd z$, the probability
of this condition is $p(|x|/\sqrt T)$ by reflection. Thus the
motion has total relative entropy
$\int b_0(x)(-\log p(|x|/\sqrt T))\dd x$ relative to free motion
with the same starts. This is finite by the quadratic vanishing
of $b_0$ and the Gaussian tail. The resulting one-colour flow,
with $A=0$ and no further loss, has current cost at most this
entropy by the stopped exponential test of
Proposition~\ref{prop:gridlimit} without stopping. The same
finite entropy argument gives the mass and square integrability
bounds and weak continuity, since the reference starting density
is bounded. Avoidance gives zero trace by the occupation argument
there. Corollary~\ref{cor:stationary} therefore bounds the desired
ratio by
\begin{equation}\label{eq:newcost}
 \sqrt{\frac{\pi}{2}}\int_{\R}\ell(u(0,x))\dd x+
 \sqrt{\frac{\pi T}{2}}\int_0^\infty
       (1-e^{-T y^2/(2w)})(-\log p(y))\dd y .
\end{equation}

We detail the certificate in \texttt{trial.py}. The two terms in
\eqref{eq:newcost} are at most $317671971/10^9$ and $40468847/10^9$.
For the first term use
$\sqrt2\,\ell''(z)=(1+z^2/2)^{-1/2}$ and the Taylor upper bound
of degree six in $z^2/2$, valid by the sign of the next derivative.
Integrate twice from $-1/2$, where the value and derivative vanish.
The resulting polynomial in $u(0,x)+1/2$ integrates term by term
by the Gaussian formula.

For the second integral let $h=2^{-13}$, $\lambda=T/(2w)$.
On $[0,h]$ use $\lambda y^2\log(2/y)$ as an upper bound.
On each later mesh interval up to eight, evaluate the increasing
factor at the right endpoint and the decreasing factor at the left.
The integrated degree-125 exponential Taylor polynomial bounds
$p$ from below as in Section~\ref{sec:tilt}. For $1-e^{-z}$ use
the degree-29 upper bound. To bound $-\log p$ reduce by powers of
two to $1/2\le q\le1$ and put $r=(1-q)/(1+q)$. The series
$2\sum_{j=0}^{13}r^{2j+1}/(2j+1)$ has remainder at most
$2/(29\cdot3^{29}(1-1/9))$ for $-\log q$, including $q=1/2$.
Beyond eight the integral is at most
$2\int_8^\infty(1-p(y))\dd y<10^{-12}$.
The script uses rational arithmetic and outward integer rounding
at scale $10^{36}$. These bounds prove the corollary.
\end{proof}
\Needspace{10\baselineskip}
\section*{Acknowledgment}
I asked for work on public conjectures with particular attention to the
strongest existing results, including research manuscripts released
outside journals. That choice of scope led here from the balanced
density estimates to the question of the logarithmic constant away
from balance. Astra, an AI assistant from OpenAI, identified the
question, developed the proofs, checked the arguments and calculations
and drafted the manuscript. Astra also derived and checked the
path large deviation principle, the reflection argument and the
two-stage cost estimate in the revisions.

\end{document}